\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=25mm,bottom=26mm,headheight=14pt,headsep=6mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,booktabs,microtype,fancyhdr,xcolor,needspace}
\usepackage{hyperref,bookmark}
\definecolor{ink}{HTML}{18365B}
\definecolor{sea}{HTML}{105A58}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdftitle={Quartic Liouville signs under three neighbouring large-prime-factor constraints},
 pdfauthor={Brice Pouly},pdfsubject={Multiplicative functions and arithmetic progressions},
 pdfkeywords={Liouville function, largest prime factor, logarithmic density, strong stationarity}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\T}{\mathbb T}

\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\D}{\mathcal D}

\newcommand{\ep}{\varepsilon}

\newcommand{\ee}{\mathrm e}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{#1}}}}
\newcommand{\subhead}[1]{\par\addvspace{.55\baselineskip}\Needspace{3\baselineskip}\noindent\textbf{#1.}\enspace}
\newcommand{\Sect}[1]{Section~\ref{#1}}
\newcommand{\App}[1]{Appendix~\ref{#1}}
\newcommand{\Thm}[1]{Theorem~\ref{#1}}
\newcommand{\Lem}[1]{Lemma~\ref{#1}}
\newcommand{\Prop}[1]{Proposition~\ref{#1}}

\newcommand{\pv}{P^{+}}
\newcommand{\ph}{\varphi}

\hypersetup{pdfinfo={DOI={10.5281/zenodo.25165463}}}
\begin{document}
\thispagestyle{plain}
\pdfbookmark[0]{Quartic Liouville signs under three neighbouring large-prime-factor constraints}{top}
\begin{center}
{\LARGE\bfseries Quartic Liouville signs under three neighbouring\\[3pt]
large-prime-factor constraints\par}
\vspace{.75em}
{\large Brice Pouly\par}
\vspace{.35em}
{\small\itshape Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\vspace{.2em}
\begin{abstract}
Let \(x=3k\) and fix \(1/3<\alpha_j<1\) for \(1\le j\le3\).
Keep \(k\) if each \(x+j\) has a prime factor exceeding
\((x+j)^{\alpha_j}\).
If the three individual success densities sum to more than two,
every rule predicting \(\lambda(x)\) from the three neighbouring
Liouville signs makes errors on a positive proportion of the
selection. We use weights \(1/k\) and allow a new rule on each interval
as its harmonic mass tends to infinity. Every limiting law contains at least ten
four-sign words on the selection. If the smallest success density is \(p>2/3\),
each sign of \(\prod_{j=0}^3\lambda(x+j)\) together with the selection
has lower harmonic probability at least \((3p-2)^3/40\).
We compare two families of progressions on a nilmanifold, changing
the initial sign while matching the time distributions at the second
neighbour. When all three exponents are \(1/2\), a finite grid and
reflection give each product sign at least \(0.00628\%\) of the
selection in the limit inferior.
\end{abstract}

\section{Can three large prime factors force a sign?}\label{intro}
Write \(\lambda(m)=(-1)^{\Omega(m)}\), where prime factors are counted
with multiplicity, and let \(\pv(m)\) be the largest prime factor,
with \(\pv(1)=1\). Suppose three consecutive integers each have a
prime factor larger than its own square root. Each such factor
contributes one minus sign. Can the three neighbouring signs now
determine the sign at the preceding integer? A constant fourfold
product would give such a rule, by multiplying the three observed
signs and choosing a fixed orientation.

We take \(x=3k\) throughout. The two factors of \(3\) at the ends
cancel in the product
\begin{equation}\label{C}
 C(k)=\prod_{j=0}^3\lambda(x+j)
     =\lambda(k)\lambda(3k+1)\lambda(3k+2)\lambda(k+1).
\end{equation}
For \(I=(U,V]\), \(1\le U<V\), put
\[
 H_I=\sum_{k\in I\cap\N}\frac1k,\qquad
 \Prob_I(B)=\frac{1}{H_I}\sum_{k\in I\cap\N}\frac{\ind_B(k)}k
 \quad(H_I>0).
\]
Write \(\E_I\) for expectation under this law. Throughout, the window
limit inferior is the limit of the infimum over \(H_I\ge L\) as
\(L\to\infty\). A single dyadic interval has bounded harmonic mass.

Fix \(1/3<\alpha_j<1\) for \(1\le j\le3\). Set
\begin{equation}\label{individual}
 H_j=\ind_{\{\pv(x+j)>(x+j)^{\alpha_j}\}},\qquad
 O_j=1-H_j,\qquad E=\{H_1H_2H_3=1\}.
\end{equation}
A site is \emph{marked} if it passes its prime-factor test. Its mean is
\(p_j=p_{\alpha_j}\), where \(p_\beta=1-\rho(1/\beta)\) in terms of
Dickman's function (\Sect{local}). Put
\[
 d=p_1+p_2+p_3-2,\qquad \tau=3\min_j p_j-2.
\]

\begin{theorem}[Both signs]\label{main}
If \(d>0\), then
\begin{equation}\label{both}
 L_*=\liminf_{H_I\to\infty}\ \min_{\sigma=\pm1}
        \Prob_I(E,C=\sigma)>0.
\end{equation}
If \(\tau>0\), one has \(L_*\ge\tau^3/40\). At the three square-root
thresholds one has \(L_*\ge0.00002075\). For each sign the intersection
\(\{k:E,\ C(k)=\sigma\}\) also has positive lower natural density.
\end{theorem}

\subhead{A common threshold}
For \(Z=2^{\lfloor\log_2 x\rfloor}\) define
\[
 E_\alpha=\bigcap_{j=1}^3\{\pv(x+j)>(2Z+3)^\alpha\}.
\]
At equal exponents the two selections differ by \(o(1)\) in harmonic
probability by \Lem{freeze}. Hence all limiting joint bounds and,
when \(d>0\), proportions within the selection hold for either choice.
For \(1/2\le\alpha<\exp(-2/3)\) one has \(d=\tau=-3\log\alpha-2>0\).
The margin vanishes at the excluded endpoint.

At \(x=84\) and \(x=90\) the three neighbours factor respectively as
\[
 (5\cdot17,\,2\cdot43,\,3\cdot29),\qquad
 (7\cdot13,\,4\cdot23,\,3\cdot31).
\]
All six displayed large primes exceed \(\sqrt{131}\). The two products
have signs \(+1\) and \(-1\). In general, on \(E_{1/2}\) write
\(x+j=a_jq_j\) with \(q_j>\sqrt{2Z+3}\) prime. Then
\(C=-\lambda(x)\lambda(a_1a_2a_3)\).

\subsection{Joint mass and the share within the selection}\label{numerical}
A limiting law is a subsequential limit of the indicated finite joint
law along windows with \(H_I\to\infty\). In such a law put
\[
 t=\Prob(E),\qquad b=\E[C\ind_E],\qquad
 m=\min_{\sigma=\pm1}\Prob(E,C=\sigma)=\frac{t-|b|}{2}.
\]
The joint mass \(m\) uses all origins. The share among selected origins
is \(m/t\). At three square roots the pair laws give
\(t\le1-3\log 2+3(\log 2)^2\). Thus the joint bound in \Thm{main}
alone gives \(m/t\ge0.00573\%\). Reflection improves this to
\(0.00628\%\) using a homogeneous Fourier bound.

\begin{theorem}[Unconditional proportions]\label{rates}
For \((\alpha_1,\alpha_2,\alpha_3)=(\alpha,\alpha,\theta)\) the upper
part of Table~\ref{tab:shares} gives lower bounds for
\(\liminf_{H_I\to\infty}\min_{\sigma=\pm1}\Prob_I(C=\sigma\mid E)\).
\end{theorem}

For a second estimate at three square roots, take the auxiliary mark
at \(x\) with exponent \(\alpha_0=1/2\) and put
\begin{equation}\label{Q}
 r=\Prob(O_2=1\mid O_1O_3=1),\qquad
 \ell=\Prob(O_1=1\mid O_0O_3=1),\qquad Q=4r-\ell .
\end{equation}
Both conditioning events have probability \((1-\log 2)^2\).

\begin{theorem}[Additional bounds under a smoothness hypothesis]\label{conditional}
In each limiting law satisfying the indicated ceiling on \(Q\), the lower
part of Table~\ref{tab:shares} gives a lower bound for each
\(\Prob(C=\sigma\mid E)\) at the three square-root thresholds.
\end{theorem}
All three ceilings remain hypotheses. Neither \Thm{main} nor
\Thm{rates} requires a bound on \(Q\).

\begin{table}[!ht]
\centering
\caption{Lower bounds per sign within the selection for exponents \((\alpha,\alpha,\theta)\).}\label{tab:shares}
\small
\renewcommand{\arraystretch}{1.08}
\begin{tabular}{@{}cccrrl@{}}
\toprule
\(\alpha\)&\(\theta\)&Hypothesis&Comparison alone&Bound per sign&Input\\
\midrule
0.450 & 0.600 & --- & \(0.00595\%\)&\(0.00618\%\)&Grid + \(K\)\\
0.479 & 1/2   & --- & ---&\(0.20957\%\)&Paired norms\\
0.480 & 1/2   & --- & ---&\(0.04403\%\)&Paired norms\\
0.4802& 1/2   & --- & \(0.0376\%\)&\(0.0418\%\)&Grid + \(K\)\\
0.487 & 0.487 & --- & \(0.0406\%\)&\(0.0452\%\)&Grid + \(K\)\\
0.490 & 0.490 & --- & \(0.0288\%\)&\(0.0320\%\)&Grid + \(K\)\\
1/2   & 0.453 & --- & ---&\(0.04257\%\)&Paired norms\\
1/2   & 0.4535& --- & \(0.0357\%\)&\(0.0397\%\)&Grid + \(K\)\\
\textbf{1/2} & \textbf{1/2}& --- & \(0.00573\%\)&\(\mathbf{0.00628\%}\)&Grid + \(K\)\\
0.510 & 0.510 & --- & \(0.0000968\%\)&\(0.000105\%\)&Grid + \(K\)\\
0.513 & 0.513 & --- & \(0.000000177\%\)&\(0.000000192\%\)&Grid + \(K\)\\
\midrule
1/2&1/2&\(Q\le1\)&---&\(0.39712\%\)&Paired norms\\
1/2&1/2&\(Q\le1.05\)&---&\(0.21297\%\)&Paired norms\\
1/2&1/2&\(Q\le1.10\)&---&\(0.03957\%\)&Paired norms\\
\bottomrule
\end{tabular}\par\smallskip
\begin{minipage}{0.96\linewidth}
\footnotesize
The comparison column uses the step grids of \App{grids} and a pairwise
upper bound on \(t\). The next column uses either reflection with
\(K=0.589286\) from \cite[Appendix B.1]{quartic}, or the separate
norm constraints of \Prop{weighted}. A dash in the comparison column
means that no separate grid calculation is quoted.
\end{minipage}
\end{table}

\subsection{Can a different rule predict the initial sign?}
Put \(W=(\lambda(x+1),\lambda(x+2),\lambda(x+3))\).
A rule may assign either initial sign to each of the eight words.

\begin{theorem}[Prediction on the selection]\label{predict}
If \(d>0\), then
\[
 \liminf_{H_I\to\infty}\ 
 \min_{P:\{\pm1\}^3\to\{\pm1\}}
 \Prob_I(E,\ \lambda(x)\ne P(W))>0.
\]
Every neighbouring word has limiting joint mass with \(E\) at least
\(d^2/16\). In every limiting law at least ten of the sixteen four-sign
words have positive mass on \(E\). The tenth largest joint mass has
positive window limit inferior.
\end{theorem}
One of the \(2^8=256\) rules may be chosen afresh for each whole
window. The two opposite contexts which admit both initial signs may
depend on the limiting law. The product rules
\(P(w)=\pm w_1w_2w_3\) give the qualitative assertion of \Thm{main}.
The cubic estimate uses a separate comparison in \Sect{connected}.

\subhead{Two uses of the same progression law}
In a limiting law \(\lambda(x)\) and the product of the three neighbouring
signs are each balanced on \(E\) by \Sect{process}. They could still agree
everywhere. We put the full marked law on arithmetic progressions in a
strongly stationary system. On a connected nilfactor, a continuous motion
can reverse the initial sign on a prescribed small fraction of points.
We vary the step at the same time so that the time distributions at
site two coincide. This gives a quantitative comparison of the two products.
When only \(d>0\) is known, a continuous approximation to the average
prediction cannot pass from positive to negative while staying away from
zero. This second argument covers all the rules in \Thm{predict}.

\subsection{Earlier results and the role of the initial sign}
The study of consecutive integers in stable sets goes back to
Hildebrand \cite{hildebrand}. For the prime factors alone, Tao and
Ter\"av\"ainen \cite[Theorems 1.12 and 1.13]{values} obtain positive
lower density for three consecutive integers with largest prime factors
exceeding \(n^\gamma\) for \(\gamma<\exp(-1/3)\), and give results for
four and five integers. Yang \cite[Theorem 1.3]{yang} studies order
relations among five neighbouring largest prime factors.

\subhead{Three prescribed signs}
A closer comparison follows from the general theorem of Tao and
Ter\"av\"ainen \cite[Theorem 1.8]{values}. If \(d>0\), then for
unrestricted \(n\), any prescribed word of three signs occurs with
positive lower natural density at \(n+1,n+2,n+3\) together with the
three individual prime-factor conditions. We give the deduction since
it explains why the same exponent \(\exp(-2/3)\) occurs here.

Put \(D_{\epsilon,\alpha}=\{m:\lambda(m)=\epsilon,\ \pv(m)>m^\alpha\}\)
for any \(1/3<\alpha<1\), and put \(p=p_\alpha\).
For weak stability in the sense of
\cite[Definition 1.6]{values}, take \(D_{-\epsilon,\alpha}\) as witness
at every scale. Multiplication by a fixed prime reverses the sign and
preserves the mark up to a set of density zero by \Lem{freeze}.
On \([X,2X]\) freeze the cutoff at \(X^\alpha\). With
\(S=\ind_{\{\pv(m)\le X^\alpha\}}\), the frozen indicator is
\((1-S+\epsilon\lambda-\epsilon\lambda S)/2\).
The four real multiplicative functions in \eqref{frozen} have respective
means \(1,1-p,0,0\) inside each fixed residue class by \Sect{local}.

For a fixed modulus \(b\), apply \cite[Lemma 3.4 and Remark 3.5]{binary}
to each function, as in \cite[Section 6]{values}. With \(W=(\log H)^5\)
the remark permits omission of the auxiliary sieve weight at a cost
\(O(W^{-0.001})\) in mean absolute error. First let \(X\to\infty\)
for fixed sufficiently large \(H\), then let \(H\to\infty\).
Averaging over the left endpoint of an interval of length \(H\)
counts each cutoff exception with weight at most \(H\) before division
by \(H\). Thus the error from freezing is \(o(1)\), with another
\(O(H/X)\) at the boundary. Summing over dyadic blocks gives
\cite[Definition 1.7]{values}, with mean \(p/(2b)\) per class relative
to the full interval length. Taking the three exponents separately,
the three densities sum to \(\sum_j p_j/2=1+d/2>1\).
For a common \(\alpha\ge1/2\) this condition is \(3(-\log\alpha)/2>1\).

This application leaves \(n\) unrestricted and \(\lambda(n)\) unobserved.
Directly inserting \(3\mid n\) into one of the sets would destroy
short-interval uniformity across residue classes. In \Sect{words} we
apply the three-term inequality of \cite[Lemma 3.1]{values} on the
components of a system retaining this class. The four-set result
\cite[Theorem 1.10]{values} requires all four densities to exceed
\((3+\sqrt2)/7\), whereas a prescribed sign has density at most \(1/2\).
The boundary result \cite[Theorem 1.9]{values} does not give the
fixed marked word at \(d=0\) under our hypotheses.

\subhead{Four signs without the selection}
For unrestricted origins, Matom\"aki, Radziwi\l\l\ and Tao
\cite[Theorem 1.6]{mrt} treat sign words of length three. Tao and
Ter\"av\"ainen \cite[Proposition 7.1 and Corollary 7.2]{structure}
bound the absolute logarithmic four-point correlation by \(1/2\)
and obtain all sixteen words in positive lower density.
On our progression the polynomial \(k(k+1)(3k+1)(3k+2)\) has four
distinct rational roots. Ter\"av\"ainen \cite[Corollary 2.1]{polynomial}
therefore gives both signs of \eqref{C} in positive lower density
without any prime-factor restriction. For the affine formulation in
\cite[Theorem 2.6]{polynomial}, translating \(k\) by one makes all
constant terms positive. The result of Ter\"av\"ainen and Walker
\cite[Theorem 1.8]{bohr} concerns a fixed convex Bohr set.
Our earlier work \cite[Theorems 1.1 and 1.2]{cofactors} counts two
cofactor signs with prime factors in prescribed windows.

\subhead{Why the unconditioned bound leaves room for perfect agreement}
On our progression and windows, \cite[Theorem 1.1 and Corollary 1.2]{quartic}
already give \(|\E C|\le B=196567331/402653184\) and mass at least
\((1-B)/16\) for each of the sixteen words before selection.
The factors of \(3\) in \eqref{C} just relabel the two endpoint signs.
Every rule errs on eight words. Removing the complement of \(E\)
therefore gives
\[
 \Prob(E,\lambda(x)\ne P(W))\ge t-(1+B)/2 .
\]
This suffices for very broad selections. At the square root,
\(t<0.362\) by \eqref{mass}, while \((1+B)/2>0.744\).

Consider a law on four sites with independent
marks \(H_i\) of mean \(p=\log 2\). Write \(E^*=\{H_0H_1H_2=1\}\).
Given the marks, choose the signs uniformly among the eight words of
product \(+1\) on \(E\cup E^*\), and among all sixteen words elsewhere.
This law is invariant under reflection, and every three signs are independent
and balanced even given the marks. Yet
\[
 r=\ell=1-p,\qquad \E C=2p^3-p^4=0.435214\ldots<B,\qquad
 \Prob(E,C=-1)=0 .
\]
This four-site example illustrates the limits of the marginal
information. It need not extend to the process of \Prop{law}.
The progression identities used below exclude perfect agreement
and perfect disagreement uniformly on the stated windows.
The argument leaves open whether the two signs are equidistributed.

Sections~\ref{local}--\ref{process} adapt the structural method of
Tao and Ter\"av\"ainen \cite{structure} and the affine-line construction of
\cite[Lemma 3.1]{quartic} to retain all the marks.
\Sect{connected} gives the two comparisons and proves the prediction
result. The step grids in \App{grids} supply the explicit joint masses.
\Sect{count} converts them to proportions and treats the other rows of
Table~\ref{tab:shares}. \Sect{examples} compares two further conditional
laws. Sections~\ref{reduce}--\ref{energy} and \App{cert} prove the Fourier
estimates. \App{divisors} returns to the coefficients of the divisor
expansion.

\section{What survives at one and two sites}\label{local}
For a fixed exponent \(1/3<\beta<1\), write
\[
 A_\beta(m)=\ind_{\{\pv(m)>m^\beta\}},\qquad
 p_\beta=\log(1/\beta)-
 \int_{2}^{\max(2,1/\beta)}\frac{\log(t-1)}t\,dt .
\]
Thus \(p_\beta=1-\rho(1/\beta)\) in terms of Dickman's function.
We give details for this range so that the mean estimates used below
include exponents on both sides of \(1/2\).

\Needspace{6\baselineskip}
\begin{lemma}[Moving and fixed cutoffs]\label{freeze}
On \([X,2X]\) one may replace \(m^\beta\) by \(cX^\beta\), for each fixed
\(c>0\), at a cost of \(o(X)\) exceptions. The same cutoff replacement is valid
when both tests are made at \(m+h\) for any fixed integer \(h\).
Also \(A_\beta(lm)=A_\beta(m)\) outside \(o(X)\) exceptions for
each fixed positive integer \(l\). These errors are \(o(1)\) in normalised
harmonic mean on arbitrary windows of divergent mass, also on a fixed
residue class.
\end{lemma}
\begin{proof}
A discrepancy requires a prime in \([c_1X^\beta,c_2X^\beta]\) dividing the
argument, for suitable fixed positive \(c_1,c_2\). For the dilation, use
\(\pv(lm)=\max(\pv(l),\pv(m))\). Counting multiples costs at most
\[
 O\left(X\!\!\sum_{\substack{c_1X^\beta\le q\le c_2X^\beta\\q\ {\rm prime}}}\!\!
 \frac1q+X^\beta\right)=o(X)
\]
by Mertens' theorem. On a fixed class the normalisation changes by a bounded
factor. Sum over complete dyadic intervals, each of bounded harmonic mass.
The two partial intervals and any fixed initial segment contribute
\(O(1)/H_I\). This proves the assertion, including the comparison of the
two cuts at \(x+j\) since \(x+j\asymp Z\).
\end{proof}

\subhead{Means on a fixed class}
Put \(S_y(m)=\ind_{\{\pv(m)\le y\}}\), a completely multiplicative function.
For \(y=X^\beta\), each of
\begin{equation}\label{frozen}
 1,\quad S_y,\quad \lambda,\quad \lambda S_y
\end{equation}
has mean, respectively, \(1,\,1-p_\beta,\,0,\,0\), up to \(o(1)\)
on \([X,2X]\) in every fixed residue class, including the non-units.
To see this, expand \(S_y\) by inclusion-exclusion over distinct primes
\(q>y\). There are at most two such primes in an integer up to \(2X\)
for large \(X\). If the modulus is \(b\), each product \(d\) occurring is
coprime to \(b\) and its multiples in the class number
\(X/(bd)+O(1)\). The number of products is \(O_\beta(X/\log X)\).
Indeed, for two primes sum \(O_\beta(X/(q\log X))\) over
\(y<q\le 2X/y\). The single prime contribution tends, after normalising,
to \(\log(1/\beta)\). For \(\beta<1/2\), the two-prime contribution tends to
\[
 \tfrac12\int_\beta^{1-\beta}\log\frac{1-v}{\beta}\,\frac{dv}{v}
 =\int_2^{1/\beta}\frac{\log(t-1)}t\,dt .
\]
The first expression follows by partial summation from Mertens' theorem
(the diagonal costs \(O(1/y)\)). The identity follows by differentiation
in \(\beta\) and the value at \(1/2\). For \(\beta\ge1/2\) the pair
contribution tends to zero.

For the signed means write \(m=dn\) and use complete multiplicativity.
For \(d\le X/R\) the prime number theorem for \(\lambda\) in fixed classes
gives \(o_{R\to\infty}(X/d)\) uniformly over the finitely many classes of
\(n\). This form follows from the prime number theorem for M\"obius in
progressions by \(\lambda(n)=\sum_{a^2\mid n}\mu(n/a^2)\), first truncating
\(a\) and counting the tail by \(O(X/(d\,a^2))\) in the prefix.
The sum of \(1/d\) is bounded in terms of \(\beta\). For \(d>X/R\)
the count of products just proved bounds the total by \(O_\beta(RX/\log X)\).
Take \(X\to\infty\) before \(R\to\infty\). Partial summation, or applying
the same argument to subintervals, gives the corresponding harmonic means
for the moving tests. In the subinterval argument one keeps the same upper
limit \(2X\) for \(d\) and replaces \(X\) in the main term by the length.

\begin{lemma}[Two marked sites]\label{pairs}
At two distinct fixed offsets from \(x=3k\), take one function at each
site from the linear span of \(1,A_\beta,\lambda,\lambda A_\beta\), allowing
finitely many fixed exponents. The harmonic mean of their product tends to
the product of their one-site means. In particular \(\lambda A_\beta\) has
mean zero and autocorrelation zero at every nonzero fixed shift in this law.
\end{lemma}
\begin{proof}
We spell out the uniformity needed to freeze both tests.
Ter\"av\"ainen \cite[Definition 1.1, Theorem 1.4 and Remark 1.8]{binary}
gives the following consequence for fixed \(h\ne0\). For
\(\omega\to\infty\), \(\omega\le\log(3X)\), the logarithmic mean of
\(g_1(m)g_2(m+h)\) on \((X/\omega,X]\) is
\[
 \left(\frac1X\sum_{X\le m\le 2X}g_1(m)\right)
 \left(\frac1X\sum_{X\le m\le 2X}g_2(m)\right)+o(1).
\]
Here \(g_i\) are real, multiplicative and bounded by one, and may vary
with \(X\). It suffices that the first function have discrepancy \(o(X)\)
from its proportional share on each fixed class in \([X,2X]\).
Indeed for a fixed tolerance this verifies the finitely many tests in
that definition. Send the tolerance to zero last.

Ignore the finitely many inputs with a non-positive argument.
For offsets \(a<b\) set \(m=3k+a\), \(h=b-a\). On such a block replace
each threshold by \(X^\beta\). The prime interval to be paid for lies between
\(c(X/\log(3X))^\beta\) and \(C X^\beta\). Its sum of prime reciprocals is
\(o(1)\), and on each full dyadic interval of the block the relative
rounding cost is \(O(X^{\beta-1}\log(3X))\). The two fragments cost
\(O(1/\log\omega)\). After expansion the first functions are from
\eqref{frozen}. Put the class restriction \(m+h\equiv b\bmod 3\)
in the \emph{second} function. Its indicator is a real linear combination
of \(1\), the principal character modulo \(3\) and the real non-principal
character modulo \(3\). Each resulting second function is admissible.
By the class means just proved the unnormalised main term is one third
of the product of means. Normalising on the class cancels this factor.
The replacement of \(1/(m-a)\) by \(1/m\) costs a summable error.

For a general window, translate and rescale to the \(m\)-variable and
discard values below \(\exp(\sqrt{H_I})\), at cost \(o(1)\).
If \(U'\) is the new lower endpoint, divide the remaining logarithmic
length into equal parts between \(L/2\) and \(L\), where
\(L=\min(\sqrt{H_I},\tfrac12\log\log U')\). Their ratios tend to infinity
and satisfy the required upper bound. The error is uniform across these
parts. Otherwise a sequence of offending parts with increasing upper
endpoints would contradict the block assertion, by prescribing \(\omega\)
at those endpoints and extending it by \(\log(3X)\) elsewhere.
A weighted average proves the lemma.
\end{proof}

\section{Transferring the marks and the origin class}\label{process}
The functions \(A_\beta\) need not be multiplicative. Their useful
property is the mean invariance under each fixed prime dilation in
\Lem{freeze}. For a related use of a frozen cutoff in an entropy
argument for two moving smoothness conditions, see Tao and
Ter\"av\"ainen \cite[Remark 3.3]{scales}. Here we adapt
\cite[Sections 3--6]{structure} to change the step jointly for the
signs and all the marks, including on the reversed progression.

\begin{lemma}[Change of step]\label{step}
Let \(b_i\) be finite-valued real sequences bounded by one and \(h_i\)
fixed integers. Suppose for all but finitely many primes \(q\) that
\[
 \frac1X\sum_{X<m\le 2X}|b_i(qm)-s_i b_i(m)|\longrightarrow0
 \quad\text{for each }i,\qquad s_i\in\{-1,1\}
\]
with \(s_i\) independent of \(q\).
On a common subsequence of harmonic windows in \(m\) of divergent mass let
\(f(a)\) be the limiting average of \(\prod_i b_i(m+ah_i)\), for every
\(a\in\Z\). On \(a\ne0\), \(f\) is uniformly approximable by even periodic
functions. If \(s=\prod_i s_i=-1\), it vanishes there.
\end{lemma}

\begin{proof}
\emph{An identity in a stationary law.}
Extend the sequences arbitrarily to non-positive arguments. Extract the law
of all \(b_i(m+t)\), \(t\in\Z\), jointly with \(m\) in the profinite integers.
Write \(B_i(t),J\) for these variables. A fixed translation of the harmonic
window costs \(o(1)\) on bounded functions. Thus the law is invariant
under \(B_i(t)\mapsto B_i(t+1)\), \(J\mapsto J+1\), and \(J\) is Haar.
For fixed \(a,q\), the dyadic errors in the hypothesis disappear also
after a fixed translation in harmonic mean. Substitute \(m'=qm\), and
move both window endpoints by the fixed factor \(q\), at cost
\(O_q(1/H_I)\). The result is
\begin{equation}\label{division}
 s f(a)-f(aq)=\E\left[\prod_i B_i(aqh_i)
          \big(q\ind_{\{J=0\bmod q\}}-1\big)\right].
\end{equation}
The factor \(q\) is the change of harmonic weight. This is the only
step requiring a dilation property of the original sequences.

\emph{Averaging the error in \eqref{division}.}
Here is a finite-alphabet entropy argument in the spirit of
\cite[Proposition 3.5 and Theorem 3.6]{structure}.
Fix \(a\), set \(N=2^r\) and let \(\mathcal P_r\) be the primes in
\([N,2N)\). Ignore the finitely many initial bands containing exceptions.
Take \(X_r\) to be the block of all letters \(B_i(t)\) on
\([-DN,DN)\), for an integer \(D>2\max_i|ah_i|+2\).
Put \(Y_r=(J\bmod q)_{q\in\mathcal P_r}\) and
\(I_r=I(X_r:Y_r\mid Y_{<r})\), using Shannon entropy with natural logarithms.
The next block is the union of two translates of this one. The residues
are permuted under translation, so conditional subadditivity gives
\[
 H(X_{r+1}\mid Y_{\le r})\le 2H(X_r\mid Y_{\le r})
   =2\{H(X_r\mid Y_{<r})-I_r\}.
\]
After division by \(2^{r+1}\) this telescopes to
\(\sum_r 2^{-r}I_r<\infty\).

Average the integrand in \eqref{division} over simultaneous translations
\(1\le t\le N\). For fixed block and residue \(J\bmod q\), its absolute
value after averaging is at most \(1+q/N\le3\), since at most one \(t\)
hits the residue. Its expectation under an independent uniform residue is
zero. Pinsker's inequality bounds the square of the resulting expectation
by \(18 I(X_r:J\bmod q)\). The Chinese remainder theorem makes all
the prime residues independent, including those in earlier bands. Hence
\[
 \sum_{q\in\mathcal P_r} I(X_r:J\bmod q)
 \le I(X_r:Y_r)\le I(X_r:Y_r\mid Y_{<r})=I_r .
\]
The last inequality follows by adding \(Y_{<r}\) to \(X_r\) and using
\(I(Y_{<r}:Y_r)=0\). Consequently
\begin{equation}\label{dyadic}
 \Delta_r(a)^2 \ll r2^{-r}I_r,\qquad
 \Delta_r(a)=\frac{1}{|\mathcal P_r|}
       \sum_{q\in\mathcal P_r}|s f(a)-f(aq)|.
\end{equation}
For each positive tolerance the exceptional \(r\)'s have finite
reciprocal sum. A diagonal choice therefore gives one sequence of
\(r\)'s tending to infinity on which \(\Delta_r(a)\to0\)
for every fixed nonzero integer \(a\).

\emph{Why two prime averages suffice.}
The stationary correlation decomposition
\cite[Theorem 4.4 and Proposition 4.5]{structure} applies to the shift
on the extracted sequence space. It gives \(f=f_1+f_2\) with \(f_1\) a
nilsequence of finite degree and
\(\E_{q\le y,\ q\ {\rm prime}}|f_2(aq)|\to0\) for every fixed \(a\ne0\).
The same holds on the prime bands by the prime number theorem.
Write \(M_r\) for uniform averaging on \(\mathcal P_r\).
Applying \eqref{dyadic} twice and using \(s^2=1\) gives
\begin{equation}\label{twoav}
 f(a)=\lim_{r\to\infty}\lim_{j\to\infty}
      M_{r,q}M_{j,l}\, f_1(aql)
\end{equation}
along the chosen sequence. Indeed, for each fixed outer prime \(q\),
\eqref{dyadic} at \(aq\) and \cite[Proposition 4.5]{structure} give
\[
 \lim_{j\to\infty}M_{j,l} f_1(aql)
 =\lim_{j\to\infty}M_{j,l} f(aql)=s f(aq).
\]
The outer band is finite while taking this limit. Averaging over its
primes and applying \eqref{dyadic} at \(a\) gives \(s^2 f(a)=f(a)\).
No estimate uniform in a growing \(q\) is needed.

By \cite[Proposition 5.6]{structure}, approximate \(f_1\) uniformly to
within \(\epsilon\) by a periodic \(P\) of period \(M\) and a finite
sum of linear images of irrational nilcharacters.
For each fixed \(a\ne0\) the latter terms have zero iterated upper limit
in modulus after the averages in \eqref{twoav}, by
\cite[Lemma 5.8 and the argument following (34)]{structure}.
Indeed the symbol of a degree \(d\) irrational nilcharacter stays
non-torsion under positive dilation by \(|a|\), which multiplies it by
\(|a|^d\) \cite[(29)]{structure}. Reflection preserves irrationality since
it is an involution preserving degree and lower-degree equivalence.
The dyadic bands follow by taking differences of prime prefix averages
in each variable, whose normalising ratios are bounded. The inner
prime range tends to infinity first.

The prime number theorem in fixed progressions evaluates the remaining
average. Products of two independent uniform units modulo \(M\) are
uniform units. Thus, for every \(a\ne0\),
\[
 \left|f(a)-\frac1{\ph(M)}\!
       \sum_{u\in(\Z/M\Z)^\times}P(au)\right|\le\epsilon .
\]
The approximant is common to all \(a\), even, and invariant under
multiplication by any unit modulo \(M\). In particular
\(|f(aq)-f(a)|\le2\epsilon\) for \(q\nmid M\). If \(s=-1\), combining
this with \eqref{dyadic} gives \(2|f(a)|\le2\epsilon\).
Let \(\epsilon\) tend to zero.
\end{proof}

\subsection{Reflection and odd products}
Take a common extraction for all required fixed shifts of the signs and
of a finite list of marks. To impose the original class, average first
over all \(m\in(3U,3V]\), multiply the factor at offset zero by
\(\ind_{3\mid m}\), and multiply the average by \(3\). This has the desired
normalisation up to \(o(1)\). For \(q\ne3\) the class indicator is unchanged
by multiplication by \(q\). A product of marks and their complements at a
single site has dilation sign \(+1\), and including \(\lambda\) there
changes it to \(-1\). These assertions follow from \Lem{freeze} by a
finite telescoping bound.

Every moment at step \(1\) thus equals its value at step \(-1\).
Translating the origin by three preserves the class, so the joint law of
the signs and marks on \(0,1,2,3\) is invariant under their reversal,
with the tests transported along with the sites. This argument concerns
two limiting step correlations. It requires no definition of
\(\lambda\) at negative large integers. All moments with an odd number
of sign factors vanish, even after imposing any configuration of the
marks. This proves the marginal assertions in \Sect{intro}.

\subsection{One system for all the progressions}
Frantzikinakis and Host \cite[Theorem 1.5]{fh} describe joint
Furstenberg systems of bounded multiplicative functions as factors
of systems with no irrational spectrum and a nilsystem--Bernoulli
decomposition on almost every ergodic component. For the moving
marks we use \Lem{step} to preserve their joint law with the signs
on every affine line, then \Lem{pairs} to fix the component means.

At each site retain its sign and the same finite list of prime-factor
indicators. Write \(X_i(t)\) for the sign of colour \(i\) at time \(t\)
and use the same time convention for the marks. A process is
\emph{strongly stationary} here if it is stationary and multiplying all
time indices by any positive integer preserves every finite-dimensional
distribution.

The covariance input is separate from the dilation argument.
McNamara \cite[Theorem 1.8]{mcn} constructs a sign sequence that
reverses under each fixed prime dilation outside a set of density zero
yet has adjacent correlations bounded strictly below zero on all
sufficiently long prefixes.

\Needspace{10\baselineskip}
\begin{prop}[Preserving the marked law]\label{law}
There is a strongly stationary process on the four colours \(0,1,2,3\)
such that the four observations at times \(c+ih\) have the extracted
arithmetic law for every \(c,h\in\Z\). For any integer \(b\), shifting
time by \(bi\) at colour \(i\) simultaneously for all \(i\) preserves the process.
On almost every ergodic component the shift \(T\) is totally ergodic.
For every colour the means of \(X_i,A_\beta,X_i A_\beta\) there are
\(0,p_\beta,0\), respectively.
\end{prop}
\begin{proof}
There are finitely many products of one-site indicators needed to specify
the law, after writing a sign test as \((1\pm\lambda)/2\).
By \Lem{step} there is a common period \(L\), a multiple of \(3\),
such that all these probabilities at steps \(D\equiv1\bmod L\), \(D>0\),
differ from those at step \(1\) by at most a given \(\epsilon\).
Following \cite[Lemma 3.1]{quartic}, for fixed positive \(v,w\) take the
limiting process obtained by observing every letter at
\begin{equation}\label{lift}
 3k+i+L(wi+vt),\qquad 0\le i\le3,\quad t\in\Z .
\end{equation}
All fixed integer offsets can be extracted in advance. Each law is
stationary in \(t\) because \(3\mid L\).

Let \(V_N\) consist of all products of the first \(N\) primes with each
exponent in \(\{0,\ldots,N-1\}\), and put \(W_N=N^2\max V_N\).
Average uniformly and independently over \(v\in V_N\) and
\(W_N<w\le2W_N\). Multiplying \(v\) by a fixed positive integer changes
a fraction \(o(1)\) of the exponent box. Replacing \(w\) by \(w+bv\)
costs at most \(|b|/N^2\) in total variation. Hence any limit as
\(N\to\infty\) is strongly stationary and also invariant under the
shear \(t\mapsto t+bi\) at colour \(i\).
On the line \(t=c+hi\) the arguments are
\[
 3k+Lvc+Di,\qquad D=1+L(w+vh).
\]
For \(N\) large this step is positive, even for negative fixed \(h\).
The common shift \(Lvc\) preserves the class. The arithmetic limits
were taken with \(v,w\) fixed, so the period bound applies on each line.
Taking a further limit as \(\epsilon\downarrow0\) proves the assertion
on the laws. Both invariances persist.

For a centred one-site letter \(G=X_i,A_\beta-p_\beta\) or \(X_iA_\beta\),
two distinct times in \eqref{lift} have distinct offsets. By \Lem{pairs}
their covariance vanishes, and the same holds after both limits. Thus
\(\|N^{-1}\sum_{h=1}^N G\circ T^h\|_2^2=\|G\|_2^2/N\).
The mean ergodic theorem gives the component means. Finally the theorem
of Frantzikinakis \cite[Theorem 6.6]{sst} identifies almost every
ergodic component of a strongly stationary process as a product of a
Bernoulli system and a totally ergodic pro-nilsystem. These products are
totally ergodic since the Bernoulli factor is mixing.
\end{proof}

\subsection{The eight words at the three marked neighbours}\label{words}
There is a useful intermediate consequence of \Prop{law}.
For \(d=p_1+p_2+p_3-2>0\) and any fixed word
\((\epsilon_1,\epsilon_2,\epsilon_3)\in\{-1,1\}^3\) we claim
\[
 \liminf_{H_I\to\infty}
 \Prob_I\bigl(E,\ \lambda(x+j)=\epsilon_j\ (1\le j\le3)\bigr)
 \ \ge\ \frac{d^2}{16}.
\]
This is a joint mass. At three square roots it is at least \(0.00039443\).

To see this, consider first three functions \(U_j\) with values in
\([0,1]\) on a totally ergodic component, of means \(b_j\) with
\(1<\sum b_j\le1+2\min b_j\). Then
\[
 \lim_{N\to\infty}\frac1N\sum_{h=1}^N
 \int\prod_{j=1}^3 U_j\circ T^{jh}
 \ \ge\ \frac{(\sum b_j-1)^2}{4}.
\]
Indeed, shift the first site to step zero. The order-one characteristic
factor \cite[Theorem 6.2]{sst} reduces this integrated average to a
Kronecker system. Its finite-dimensional rotation factors are connected
by total ergodicity and hence are tori. On each, the step average is the
Haar progression integral by character approximation and ergodicity.
Apply the first case of \cite[Lemma 3.1]{values}, based on
\cite[Corollary 3]{pollard}, with coefficients \(0,1,2\). Conditional expectations on the finite factors preserve the
means, and telescoping under the integral bounds approximation errors
by the sum of the three \(L^1\) errors.

Now take \(U_j=A_{\alpha_j}(1+\epsilon_j X_j)/2\) in colour \(j\)
at time zero. By \Prop{law} the component means are \(p_j/2\).
They sum to \(1+d/2\), and \(d\le\min p_j\) since any two means
of marks sum to at most two. The first case therefore applies on
almost every component. Integration gives the claim, since each step
has the extracted law. The event places no restriction on the initial sign.

\section{Comparing progressions with different steps}\label{connected}
The law in \Prop{law} is preserved along every line before decomposition
into ergodic components. We first average over the step and then work
on each component. This order matters. We do not assume that the
individual step laws coincide on a component.

\subsection{The progression measure on a connected nilfactor}
On an invertible totally ergodic probability system define the triple average
\[
 \D(g_1,g_2,g_3)=L^2\!-\!\lim_{N\to\infty}
 \frac1N\sum_{h=1}^N\prod_{j=1}^3 g_j\circ T^{jh}.
\]
Existence and the characteristic factor of order two are the Host--Kra
theorem \cite{hk}, in the form recorded in \cite[Theorem 6.2]{sst}.

\begin{lemma}[Uniform approximation]\label{dual}
For real inputs of modulus at most one, \(\D(g_1,g_2,g_3)\) is
arbitrarily well approximated in \(L^\infty\) by the pullback of a real
continuous function on a connected nilsystem of step at most two.
\end{lemma}
\begin{proof}
Telescoping the product at each \(h\) bounds the difference of two finite
averages by the sum of the three single averages of
\(|g_j-g'_j|\circ T^{jh}\). Since \(T^j\) is ergodic, each converges in
\(L^2\) to the corresponding \(L^1\) norm. Choose a single subsequence on
which both triple averages and all three error averages converge almost
everywhere to their \(L^2\) limits. The pointwise bound then gives
\begin{equation}\label{sup}
 \|\D(g_1,g_2,g_3)-\D(g'_1,g'_2,g'_3)\|_\infty
       \le\sum_{j=1}^3\|g_j-g'_j\|_1 .
\end{equation}
First project the three inputs to the characteristic factor. On this
inverse limit approximate them in \(L^1\) by continuous real functions
bounded by one on a single finite-dimensional nilfactor \(Y=G/\Gamma\).
One can first take conditional expectations and then approximate by
continuous functions and clip to \([-1,1]\). The finitely many connected
components of \(Y\) would form a finite permutation factor, so total
ergodicity forces \(Y\) to be connected.

Write the translation as \(a\) and use \(G=\langle G^\circ,a\rangle\),
restricting to this transitive subgroup if necessary. Connectedness
is asserted for the quotient \(Y\). The group \(G\) itself may have
several components. For connected \(G\) and triples, see Lesigne
\cite{lesigne}. For continuous inputs \(g'_j\) we use Ziegler's
formula \cite{ziegler} as stated in \cite[Theorem 6.3]{sst}. It
represents the limit at \(g\Gamma\) by
\begin{equation}\label{ziegler}
 \int_{H/\Delta}\prod_{j=1}^3 g'_j(gy_j\Gamma)\,d\nu(y).
\end{equation}
Here \(H=\{(b,b^2c,b^3c^3):b\in G,\ c\in[G,G]\}\),
\(\Delta=H\cap\Gamma^3\), and \(\nu\) is normalised invariant measure.
The formula also covers rotations with \(c=1\). Replacing \(g\) by
\(g\gamma\), \(\gamma\in\Gamma\), conjugates the three fibre coordinates
by \(\gamma\). Simultaneous conjugation normalises \(H\) and \(\Delta\),
and preserves the invariant probability on \(H/\Delta\) by uniqueness.
The integral is consequently well defined on \(Y\). It is continuous
by dominated convergence. Apply \eqref{sup} to the projected inputs.
The same proof treats finitely many triples on one common factor.
\end{proof}

\subhead{Approximating the whole law}
On a totally ergodic component use the letter \(X_0\) at the origin
and \(X_j A_{\alpha_j}\) in colour \(j>0\), with zero denoting a failure.
Let \(I_{j,e}\) be the indicator of letter \(e\) in colour \(j\).
The probability of a word in the step-averaged law is
\[
  \int I_{0,e_0}\D(I_{1,e_1},I_{2,e_2},I_{3,e_3}).
\]
These numbers are limits of probabilities on a finite alphabet.
Project the last three inputs onto the characteristic factor. The
resulting triple average is measurable there, so we can also project
the first input. Approximate all these projections simultaneously
by conditional expectations \(P_{j,e}\) on \(Y\) as in \Lem{dual}.
For each word the error is bounded by the sum of the four \(L^1\)
errors, by telescoping the integrated averages. The functions
\(P_{j,e}\) are nonnegative, sum to one at each site and preserve
the one-site masses exactly.

Let \(\nu_4\) be the law obtained by first choosing \(g\Gamma\)
with Haar probability, then choosing \(y\Delta\) with law \(\nu\)
in \eqref{ziegler} and forming
\[
 (Y_0,Y_1,Y_2,Y_3)=(g\Gamma,gy_1\Gamma,gy_2\Gamma,gy_3\Gamma).
\]
The conjugation argument above makes the conditional law independent
of the representative \(g\). Integrating products of continuous functions
gives the progression averages by \eqref{ziegler}. This extends to
bounded measurable inputs by \(L^1\) approximation, since each marginal
is Haar. Every pair of distinct coordinates is independent. Indeed,
the step average for sites \(i,j\) reduces by translation to the
mean ergodic theorem for the ergodic power \(T^{j-i}\).

Adjoin independent uniform circle variables \(U_j\), independent also
of the four points. Partition each circle into intervals of lengths
\(P_{j,e}(Y_j)\) in a fixed order and read off the corresponding letter
\(L_j\) at \(Z_j=(Y_j,U_j)\). Conditional on the four \(Y_j\) these
draws are independent. Hence
\[
 \Prob\bigl(L_j(Z_j)=e_j,\ 0\le j\le3\bigr)
    =\int_{Y^4}\prod_{j=0}^3 P_{j,e_j}(Y_j)\,d\nu_4 .
\]
This realises the projected law by deterministic functions on
\(Y\times\T\). The points \(Z_j\) remain pairwise independent.
In particular \(L_0\) is a balanced sign and
\(u_j=\Prob(L_j=0)=1-p_j\) for \(j>0\).
We call this a finite-dimensional model. A lower bound on a word event
that depends only on these one-site masses passes to the component
law by the preceding approximation. The flows used to prove the bound
may vary with the model.

\subsection{Moving the four points}
\begin{lemma}[Affine displacements]\label{flow}
For each one-parameter subgroup \(S_t\) of \(G^\circ\times\T\), the
law of the four points is invariant under
\begin{equation}\label{motion}
 Z_j\longmapsto S_{a+jb}Z_j,\qquad 0\le j\le3,\qquad a,b\in\R .
\end{equation}
For any \(0<\eta<1/2\) one can choose such a flow so that, writing
\[
 f_j(t)=\Prob\{L_j(Z_j)L_j(S_tZ_j)=-1\},
\]
one has \(f_0(1)=\eta\) and \(f_0(t)\le\lceil |t|\rceil\eta\)
for every \(t\). All \(f_j\) are even, continuous and zero at zero.
\end{lemma}
\begin{proof}
Write \(g_t\) for the group coordinate of \(S_t\). A common
translation by \(g_a\) changes the Haar starting point. For the step
change, fix a representative \(g\) of that point. Writing
\(c=g^{-1}g_b g\), left multiplication of the fibre tuple by
\((c,c^2,c^3)\in H\) sends \(gy_j\Gamma\) to \(g_{jb}gy_j\Gamma\).
This preserves the fibre law. The two operations compose since they
use one flow. The circle variables have invariant product law.
This proves \eqref{motion} without assuming that \(G\) is connected.

Evenness follows by invariance of the single-site law. Continuity
follows by strong continuity of translations on \(L^1\), applied to
the indicators of the two nonzero letters. A transition involving
zero never counts in \(f_j\).

The group \(G^\circ\) acts transitively on \(Y\), since all its
orbits are open and \(Y\) is connected. Thus \(G^\circ\times\T\)
acts transitively on the extended space. The unique element of least
norm in the closed convex hull of all translates of \(L_0\) in \(L^2\)
is invariant. It is constant by transitivity and zero by centring.
Consequently some translate has inner product with \(L_0\) less
than \(1-2\eta\). This group is connected and at most two-step
nilpotent, so that translate lies on a one-parameter subgroup.
Indeed it is a product of exponentials by connectedness, and in
step two the Baker--Campbell--Hausdorff formula combines them into
one exponential on the simply connected cover.

Since \(L_0\) takes only the values \(\pm1\), its change probability
at the chosen translate exceeds \(\eta\). Rescale at the first positive
time at which it equals \(\eta\). Then \(f_0(t)\le\eta\) for \(|t|\le1\).
The event of a change over two successive moves is contained in the
union of the two change events, so \(f_0\) is subadditive. Dividing a
move into \(\lceil|t|\rceil\) pieces proves the bound. We use no such
subadditivity for the three marked letters.
\end{proof}

\subsection{One fixed neighbour and two families of steps}
Fix a sign \(\sigma\), choose the flow of \Lem{flow} and write
\(m_\sigma=\Prob(\prod_{j=0}^3L_j(Z_j)=\sigma)\) in the model.
The zero letter incorporates the selection.

\begin{lemma}[One fixed neighbour]\label{localmove}
Let \(i,j,k\) be a permutation of \(1,2,3\). For affine displacements
\(t_l=a+lb\) with \(t_k=0\),
\begin{equation}\label{fixed}
 2m_\sigma\ge
 f_i(t_i)\bigl[1-u_k-2u_j-f_0(t_0)-f_j(t_j)\bigr].
\end{equation}
\end{lemma}
\begin{proof}
Condition on a change between nonzero letters at \(i\), unless it has
probability zero, when the inequality is immediate. The fixed site \(k\)
fails with probability \(u_k\), and \(j\) fails at either time with
probability at most \(2u_j\). The other possible sign changes cost at
most \(f_0(t_0)+f_j(t_j)\). Each cost uses independence of one point
from \(Z_i\). Outside these exceptions the two products are opposite
and nonzero, so one equals \(\sigma\). Remove the conditioning and
bound the union of the two product events by \(2m_\sigma\) using
\eqref{motion}.
\end{proof}

\begin{lemma}[Two families]\label{families}
Take \(h,h'\) independent of each other and of the points, with the
same probability law on \(\R\). For a real parameter \(\beta\) put
\[
 t_j=jh,\qquad t'_j=1+j(h'-\beta),\qquad
 r_j=\|\mathcal L(t_j)-\mathcal L(t'_j)\|_{\rm TV}\quad(j>0),
\]
where the distance is the supremum of probability differences over
measurable sets. Then
\begin{equation}\label{twolists}
 2m_\sigma\ge\eta(D-\sqrt V),\qquad
 D=1-\sum_{j=1}^3u_j(1+r_j),\qquad
 V=\sum_{j=1}^3\E_{h,h'} f_j(t'_j-t_j).
\end{equation}
\end{lemma}
\begin{proof}
Condition on the change \(B_0\) at the origin between times zero
and one. It has probability \(\eta\). For a fixed tuple of points
let \(a,a'\) be the fractions of steps in the two families on which
the three marks are present. Let \(b_j,b'_j\) be the corresponding
failure fractions at \(j\). Then
\[
 \min(a,a')\ge1-\sum_j\max(b_j,b'_j).
\]
The two time laws at \(j\) have a common submeasure of mass \(1-r_j\)
(take the smaller of their densities relative to their sum). Bound
the maximum by counting the common part once and adding the two
remainders. The resulting measure has mass \(1+r_j\). Since \(Z_j\)
is independent of \(Z_0\), the conditional expectation of this cost
is \(u_j(1+r_j)\).

From each successful fraction remove all steps giving product \(\sigma\).
The sum of the two removed fractions has conditional mean at most
\(2m_\sigma/\eta\) by \eqref{motion}. Let \(c,c'\) be the fractions
left. On \(B_0\), a pair of remaining steps has full products both
equal to \(-\sigma\) and opposite initial signs. At least one neighbouring
letter must change between nonzero values. At fixed points the two
step draws are independent, so the probability of a remaining pair is
\(cc'\). Now fix the two steps instead. Since \(B_0\) depends only on
\(Z_0\), pairwise independence and invariance of the one-site measure give,
for \(j=1,2,3\),
\[
 \Prob\bigl(L_j(S_{t_j}Z_j)L_j(S_{t'_j}Z_j)=-1
           \mid B_0,h,h'\bigr)=f_j(t'_j-t_j).
\]
Taking a union bound over the three neighbours and averaging over the
steps gives \(\E[cc'\mid B_0]\le V\). Therefore
\[
 D-2m_\sigma/\eta\le \E[\min(c,c')\mid B_0]
 \le \E[\sqrt{cc'}\mid B_0]\le\sqrt V .
\]
The three neighbours need not be conditionally independent.
\end{proof}

\subsection{A cubic bound without numerical subdivision}\label{cubic}
\begin{proof}[Proof of the cubic bound in \Thm{main}]
Suppose \(0<\tau<1\), so \(u_j\le(1-\tau)/3\). Choose
\[
 \eta=11\tau^2/50,\qquad b=\tau^2/10,\qquad
 L=(1-\tau)/\tau,\qquad \beta=1/2 .
\]
Use the uniform distribution on \([0,L]\) in \Lem{families}.
The time laws at the second neighbour coincide. Since
\(r_j\le |1/j-1/2|/L\), the remaining two distances cost at most
\(2\tau/9\), giving \(D\ge7\tau/9\).
Set \(N=\lceil\max(3L/2+3/4,2L)\rceil\). Then
\[
 N\le\max(3/(2\tau)+1/4,\,2/\tau-1),\qquad
 N\eta+b\le97\tau/200 .
\]
Indeed the two resulting upper bounds for \((N\eta+b)/\tau\)
are \(0.33+0.155\tau\) and \(0.44-0.12\tau\).

Suppose \(2m_\sigma<\tau^3/20\). Use \eqref{fixed} with
\((-s,0,s,2s)\), taking \(i=2,3\) in turn. Neither \(f_2(s)\)
nor \(f_3(2s)\) can reach \(b\) first on \([0,N]\). At a first
hit the other is at most \(b\), and
\[
 2m_\sigma\ge b(\tau-N\eta-b)>\tau^3/20.
\]
Next use \((3s,2s,s,0)\) with \(i=1\). Since \(f_2(s)<b\)
for \(|s|\le N\), the same inequality gives \(f_1(2s)<b\)
whenever \(3|s|\le N\). The differences in \eqref{twolists}
have absolute values at most \(L+1/2,2L,3L+1/2\), respectively.
Our choices cover all of them. Thus \(V\le3b\) and
\[
 2m_\sigma\ge \frac{11}{50}
           \left(\frac79-\sqrt{\frac3{10}}\right)\tau^3
        >\tau^3/20 ,
\]
a contradiction. The same conclusion for \(\tau=1\) follows by using
any smaller positive margin and taking its limit.

This bound holds on every finite-dimensional model, with the same
one-site probabilities. Passing to the limit of their letter laws
proves it on almost every component. Dominated convergence for the
step averages integrates the bound back to the extracted arithmetic
law by \Prop{law}. If the window limit inferior were smaller, we could
extract a violating law along windows with a fixed offending sign.
\end{proof}

\Needspace{8\baselineskip}
\subhead{Unequal failure probabilities}
There is a useful variant when one test is much harder than the
other two. Order the success densities as
\(p_{(1)}\le p_{(2)}\le p_{(3)}\).
\begin{cor}\label{asym}
If \(\delta=p_{(1)}+2p_{(2)}-2>0\), then \(L_*\ge\delta^3/200\).
\end{cor}
\begin{proof}
Let \(k\) have the largest failure probability. With this site fixed,
the failure cost in \eqref{fixed} is at most \(1-\delta\). The same
holds when \(k\) changes and a different neighbour stays fixed.
Also \(\sum u_j\le1-\delta\). Choose
\[
 \beta=2/3,\quad L=(1-\delta)/\delta,\quad \eta=\delta^2/25,
 \quad b=\delta^2/20,\quad T_*=3L+1 .
\]
For uniform steps on \([0,L]\) all \(r_j\le1/(3L)\), so \(D\ge2\delta/3\).
All three time differences have modulus at most \(T_*\).

Suppose \(2m_\sigma<\delta^3/100\). Take the displacements
\(t_i=(i-k)s\) for \(|s|\le2T_*\). The two moving neighbours
cannot first reach change probability \(b\), since the cost at the
origin is at most \(\lceil6T_*\rceil\eta\le18\eta/\delta\) and
\(b(\delta-18\eta/\delta-b)>\delta^3/100\).
Thus \(f_i(t)<b\) for \(i\ne k\), \(i>0\), whenever \(|t|\le2T_*\).
To move \(k\) by \(|t|\le T_*\), fix another neighbour \(j\) and take
\(t_i=(i-j)t/(k-j)\). The third neighbour moves by at most \(2T_*\)
and the origin by at most \(3T_*\). Equation \eqref{fixed} gives
\(f_k(t)<b\) as well. Now \eqref{twolists} gives
\(2m_\sigma\ge\eta(2\delta/3-\sqrt{3b})>\delta^3/100\).
Pass to the arithmetic law as above.
\end{proof}
For instance \((0.45,0.45,0.60)\) has \(d=\delta=0.08636256\ldots\)
and \(\tau<0\). The step grid in \App{grids} improves the numerical
bound for this example and at seven other choices of thresholds.

\subsection{The sum condition and the ten words}\label{decision}
\begin{proof}[Proof of \Thm{predict} and of positivity in \Thm{main}]
Assume only \(d>0\). On a totally ergodic component write
\(A_j=A_{\alpha_j}\) in colour \(j\) and put
\[
 V_0=\D(A_1,A_2,A_3),\quad
 U_{j,e}=A_j\ind_{\{X_j=e\}},\quad
 B_P=\sum_{\epsilon\in\{\pm1\}^3}P(\epsilon)
               \D(U_{1,\epsilon_1},U_{2,\epsilon_2},U_{3,\epsilon_3}).
\]
The product of three marks is at least their sum minus two.
Ergodicity of each \(T^j\) gives \(V_0\ge d\) almost everywhere.
The summands before weighting by \(P\) are nonnegative and sum to
\(V_0\), so \(|B_P|\le V_0\). The step-averaged error mass is
\(\frac12\int(V_0-X_0 B_P)\). Zero error would force
\(B_P=X_0 V_0\) almost everywhere.

Apply \Lem{dual} to the eight triples on one connected factor,
with errors summing to less than \(d/2\). The resulting continuous
approximation to \(B_P\) takes both signs since \(X_0\) is balanced.
Yet its inverse image of \((-d/2,d/2)\) is open and Haar null,
hence empty by full support. This contradicts connectedness.
Each rule therefore has positive error on almost every component.
Integration gives positive error in every extracted law.
There are only \(2^8\) rules. Extracting a law along a sequence
of windows and fixing a minimising rule on a subsequence proves
the uniform assertion. The two rules
\(P(\epsilon)=\pm\epsilon_1\epsilon_2\epsilon_3\) give the two
signs in \eqref{both}.

For each context \(w\) let \(a_w^\pm=\Prob(E,W=w,\lambda(x)=\pm1)\)
in a limiting law. The least possible error is
\(R=\sum_w\min(a_w^+,a_w^-)\). Some context has both masses at
least \(R/8\), and so does its negative by the odd-moment cancellation
in \Sect{process}. Each of the other six has a mass at least \(d^2/32\)
by \Sect{words}. Thus the tenth largest mass is at least
\(\min(R/8,d^2/32)\). The uniform claim follows by extraction.

Finally, if the ordinary density \(a_X\) up to \(X\) of either
intersection in \Thm{main} tended to zero on a subsequence, take
\(\omega_X=\min(\sqrt X,a_X^{-1/2})\), with \(0^{-1/2}=+\infty\).
Then \(\omega_X\to\infty\) and \(\omega_Xa_X\to0\).
The harmonic probability of the intersection on
\((X/\omega_X,X]\) is at most
\((1+o(1))\omega_Xa_X/\log\omega_X\), contradicting \eqref{both}.
This proves the natural-density assertion, also for the common
cutoff by \Lem{freeze}.
\end{proof}

For instance, take \(\alpha_1=\alpha_2=\exp(-5/8)\) and \(\alpha_3=0.45\).
Then \(p_1=p_2=5/8\) and \(p_3\ge\log(20/9)-(2/9)^2/4>3/4\)
by the integral in \Sect{local}. Thus \(d>0\) while both cubic
bounds have negative margins \(\tau=\delta=-1/8\).

For a common density \(p\), pairwise independence gives the additional
bounds
\begin{equation}\label{mass}
  2p^2-p\le t\le 1-3p+3p^2 .
\end{equation}
For the lower bound take the two pairs containing the first marked
site and subtract its marginal. For the upper bound apply
inclusion-exclusion to the complements. At the square root the
endpoints are \(0.26775884\ldots\) and \(0.36191750\ldots\).

\section{From joint masses to proportions}\label{count}
The preceding argument gives a lower bound for each joint mass. To
improve the share within the selection, we use reflection in the
arithmetic law. All probabilities in this section refer to this law
after integration over the ergodic components.
For \(1/3<\alpha,\theta<1\) set \(\alpha_1=\alpha_2=\alpha\), \(\alpha_0=\alpha_3=\theta\) and
\[
 p=p_\alpha,\quad s=p_\theta,\quad u=1-p,\quad a=1-s,\quad
 J=H_1H_2,\quad t=\Prob(E),\quad m=\min_{\sigma=\pm1}\Prob(E,C=\sigma).
\]
We assume \(2p+s>2\), so \(t\ge2p+s-2>0\). Give a successful endpoint weight
one and an unsuccessful one weight \(z\), writing
\[
 w_z(H)=z+(1-z)H,\qquad v=\E w_z(H_3)^2=s+az^2.
\]
We state the analytic estimate first to make clear the precision needed
from the Fourier argument.

\begin{prop}[Two bounds on the norms]\label{weighted}
Suppose \(0.46\le z\le1\), \(p,s\ge\log 2\) and \(p\le v\).
In any row for which \(v\ge v_*\) one has
\begin{equation}\label{ineq}
 \left|\E[CJw_z(H_0)w_z(H_3)]\right|\le \kappa p v .
\end{equation}
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
\(v_*\)&\(0.7580\)&\(0.7698\)&\(0.7898\)&\(0.8000\)\\
\(\kappa\)&\(0.58550\)&\(0.58510\)&\(0.58468\)&\(0.58448\)\\
\bottomrule
\end{tabular}
\end{center}
\end{prop}
\noindent
The proof occupies Sections~\ref{reduce}--\ref{energy} and \App{cert}.
We also use the homogeneous form of \eqref{ineq} with
\(\kappa=K=294643/500000\) for every \(0\le z\le1\). This follows
from \eqref{budgets} and \eqref{homogeneous} with \(D=pv\) on each
component. It requires neither an ordering of \(p,v\) nor a lower
bound of \(\log 2\) for the two mark probabilities.

\subsection{Counting the minority only once}
Put \(b_{00}=\E[O_0JO_3]\). In the following table the entries are joint
masses with \(J=1\). Their sum is \(p^2\) by \Lem{pairs}.
Reflection gives the same signed law on \(10\) and \(01\).
\[
\begin{array}{c|cccc}
(H_0,H_3)&11&10&01&00\\ \hline
\text{mass}&2t-p^2+b_{00}&p^2-t-b_{00}&p^2-t-b_{00}&b_{00}\\
\text{weight}&1&z&z&z^2
\end{array}
\]
Orient \(C\) so its majority sign on \(E\) is positive. Write
\(m_{ij}\) for the joint negative mass in the corresponding cell.
Then \(m=m_{11}+m_{01}\) and \(m_{10}=m_{01}\). Even if every sign
in \(00\) is negative, the oriented sum is at least
\[
 (2t-p^2+b_{00})+2z(p^2-t-b_{00})-z^2b_{00}-2(m_{11}+2zm_{01}).
\]
Thus either form of \eqref{ineq} implies, with \(A_z=2z+z^2-1\),
\begin{equation}\label{fund}
 \begin{split}
 2\max(1,2z)m&\ge F(t,b_{00};z),\\
 F(t,b_{00};z)&=2(1-z)t+(2z-1)p^2-A_zb_{00}-\kappa p(s+az^2).
 \end{split}
\end{equation}
The factor \(\max(1,2z)\) records the difference between seeing a
minority sign once in the cell \(11\) and twice in the reflected pair.

\subsection{Combining the two lower bounds}\label{gridcross}
For each row of Table~\ref{tab:grids}, \Prop{gridprop} gives \(2m\ge M\).
Inclusion-exclusion and the pair laws give
\[
 t\le T=p^2-a(2p-1)=1-2u-a+u^2+2ua .
\]
Thus \(m/t\ge M/(2T)\), which gives the comparison column of
Table~\ref{tab:shares}. To use the unknown \(t\) more efficiently,
choose the rational weight \(z=0.41421356\) just below \(\sqrt2-1\).
Then \(2z<1\) and \(1-2z-z^2=0.0000000067121264>0\). Thus the
\(b_{00}\) term is nonnegative, and the homogeneous form of
\eqref{fund} yields
\[
 2m\ge\max\{M,\,2(1-z)t-R_z\},\qquad
 R_z=(1-2z)p^2+Kp(s+az^2).
\]
After division by \(2t\), the first term decreases and the second
increases. At their intersection \(t=(R_z+M)/(2(1-z))\) we obtain
the uniform bound
\[
 \frac mt\ge\frac{M(1-z)}{R_z+M}.
\]
For the three square roots \(M=0.00004150\) gives
\(100m/t>0.00628001794\), hence the entry \(0.00628\%\).
This entry uses the grid and the homogeneous estimate alone.
\App{grids} checks all eight substitutions labelled \emph{Grid + \(K\)}.
Reflection is needed only in the integrated law.

\subsection{A constraint from the overlap of two triples}
Put \(w=\E[O_1O_2O_3]\). By inclusion-exclusion and the pair laws,
\[
 T=p^2-a(2p-1),\qquad t=T-w,\qquad t_0=T-u^2/2 .
\]
Let \(i=O_0+O_3\) and \(j=O_1+O_2\). The identity
\[
 O_0JO_3+(O_0+O_3)O_1O_2
   = O_0O_3+O_1O_2-\ind_{\{(i,j)=(2,1)\}}-\ind_{\{(i,j)=(0,2)\}}
\]
follows by checking \(j=0,1,2\). Its left side has mean \(b_{00}+2w\)
by reflection. Consequently
\begin{equation}\label{overlap}
 b_{00}\le a^2,\qquad b_{00}\le a^2+2(t-t_0).
\end{equation}
The second inequality becomes useful precisely when the selection has
smaller mass than \(t_0\).

\begin{proof}[Completion of the proof of \Thm{rates}, given \Prop{weighted}]
Take \(z\ge z_0=(\sqrt{17}-3)/2\), so \(A_z\ge1-z\), and set
\(\Phi=F(t_0,a^2;z)\). If \(t\le t_0\), the second inequality of
\eqref{overlap} gives \(F(t,b_{00};z)\ge\Phi\). For \(t\ge t_0\) the first
gives \(F(t,b_{00};z)\ge\Phi+2(1-z)(t-t_0)\). Dividing by \(4zt\) in
\eqref{fund} yields, for \(t_0>0\),
\begin{equation}\label{uncond}
 \frac mt\ge\min\left\{\frac{1-z}{2z},\,
             \frac{\max(0,\Phi)}{4zt_0}\right\}.
\end{equation}
For the first four substitutions below use \(z=z_0\).
For the last two take \(\kappa=0.58448\) and
\(z=(p^2-t_0-a^2)/(a^2+\kappa pa)\), the vertex of the quadratic in \(z\).
The table gives lower decimal bounds from the rational checks in
\App{cert}.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
\(\alpha\)&\(\theta\)&\(z\) (lower bound)&\(v\) (lower bound)&\(\kappa\)&\(\Phi\) (lower bound)\\
\midrule
0.479&0.5&0.561552&0.789910&0.58468&0.00169490\\
0.480&0.5&0.561552&0.789910&0.58468&0.00035396\\
0.4802&0.5&0.561552&0.789910&0.58468&0.00008590\\
0.487&0.487&0.561552&0.807476&0.58448&0.00019370\\
0.5&0.453&0.618399&0.865624&0.58448&0.00036789\\
0.5&0.4535&0.614649&0.864061&0.58448&0.00008782\\
\bottomrule
\end{tabular}
\end{center}
For example, in the second row \(t_0=0.35789550\ldots\), so the second
term of \eqref{uncond} is greater than \(0.0004403\).
Here \(\alpha,\theta\le1/2\), so monotonicity of the tests gives
\(p,s\ge p_{1/2}=\log2\), including equality at the endpoint.
The interval calculations check \(0.46\le z\le1\), \(p\le v\), the
coefficient threshold \(v\ge v_*\) and each printed lower bound.
Rows one, two and five give the paired-norm
entries of the unconditional part of Table~\ref{tab:shares}. In the
other three rows the comparison in \Sect{gridcross} is stronger.
The bounds hold for every limiting law, hence for
the window limit inferior.
\end{proof}

\subhead{Comparison with the homogeneous estimate}
Keep the counting argument fixed. Write \(\Phi_k(z)\) for
\(F(t_0,a^2;z)\) with coefficient \(k\) in place of \(\kappa\).
The homogeneous bound \(K=294643/500000\) of
\cite[Appendix B.1, (B.4)]{quartic} gives
\[
  \max_{z_0\le z\le1}\Phi_K(z)<-0.00097
   \qquad\text{in all six rows.}
\]
Indeed the quadratic coefficient is \(-a^2-Kpa<0\), so one evaluates
at the point of \([z_0,1]\) nearest to
\((p^2-t_0-a^2)/(a^2+Kpa)\). The enclosures in \App{cert} certify
all six inequalities. Thus optimising this weight alone in
\eqref{uncond} gives zero in every row. The separate norm constraints
in \Prop{weighted} make all six margins positive.

\subsection{What the two smooth triples would suffice to prove}
At the three square-root thresholds take \(p=s=\log2\), \(a=u=1-p\),
\(T=1-3p+3p^2\). With \(r,\ell,Q\) from \eqref{Q}, set
\[
 g=\frac{\E[O_0O_1O_2O_3]}{u^2},\qquad h=\ell-g .
\]
We have \(h\ge0\), \(r-g\ge0\), and
\begin{equation}\label{smoothident}
 t=T-u^2r,\qquad b_{00}=u^2(1-2\ell+g).
\end{equation}
Indeed, among two smooth endpoints, the two middle failures have the
same conditional frequency by reflection, and their overlap is \(g\).

\begin{proof}[Proof of \Thm{conditional}, given \Prop{weighted}]
At \(z=1/2\) the \(p^2\) term in \eqref{fund} drops out, \(v>0.7698\),
and \(\kappa=0.58510\) is available. The formula becomes
\[
 2m\ge \frac{u^2}{4}(q_c-Q+h),\qquad
 q_c=\frac{4[T-\kappa p(p+u/4)]}{u^2}-1=1.1110158622\ldots .
\]
Since \(r\ge Q/4\), we have \(t\le T-u^2Q/4\).
The resulting quotient decreases with \(Q\) since \(u^2q_c<4T\).
For \(Q\le q<q_c\) this gives
\begin{equation}\label{qeasy}
 \frac mt\ \ge\ \frac{u^2(q_c-q)}{8T-2u^2q}.
\end{equation}
This proves the entry for \(q=1.05\). To compare \eqref{qeasy} with
the unconditional proportion \(\pi_0=0.0000628\), solve for equality.
The right side equals \(\pi_0\) at
\[
 q=\frac{q_c-8T\pi_0/u^2}{1-2\pi_0}=1.1092241064\ldots .
\]
Above this value the half-weight estimate alone gives no improvement.

For the other two entries let \(\pi\) be the proposed lower bound as
a fraction. Put \(t_q=T-u^2q/3,\ \xi_q=u^2(1-q/3)\) and
\(L=2(1-z)-2\pi\). Substituting \eqref{smoothident} gives the identity
\begin{align}
 F(t,b_{00};z)-2\pi t
 &= F(t_q,\xi_q;z)-2\pi t_q \notag\\
 &\quad+\frac{u^2}{3}\big\{(L-A_z)(q-Q)
       +(L-4A_z)(r-g)+(7A_z-L)h\big\}.\label{qsigned}
\end{align}
The choices below have \(z\le1/2\) and all three coefficients in braces
nonnegative. The last column is a strict lower bound.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(q\)&\(z\)&\(\pi\)&\(\kappa\)&\(F(t_q,\xi_q;z)-2\pi t_q\)\\
\midrule
1&0.46671&0.0039712&0.58550&\(1.69\cdot10^{-8}\)\\
1.10&0.49994&0.0003957&0.58510&\(4.41\cdot10^{-8}\)\\
\bottomrule
\end{tabular}
\end{center}
Thus \eqref{fund} and \eqref{qsigned} give \(m\ge\pi t\).
Only the nonnegativity of the differences involving \(g\) was used.
\end{proof}

At \(z=1/2\), using \(K\) in place of \(0.58510\) would give
\(q_c=1.01612237\ldots\). For \(Q\le1\) even this choice gives
\(0.0560786\%\) by \eqref{qeasy}. The larger bound \(0.39712\%\)
uses the weight \(0.46671\) and the additional information retained
in \eqref{qsigned}. Neither comparison bounds the actual value of \(Q\).

\section{Two comparisons of conditional laws}\label{examples}
\subsection{A band at one integer}
The condition at a single integer gives a useful scale for comparison.
Let \(B(k)=\ind_{\{\sqrt{k}<\pv(k)\le k^{9/10}\}}\).
This event concerns only the initial integer \(k\) on the right of
\eqref{C}. Here the homogeneous bound from \cite[Appendix B.1]{quartic}
suffices once the ends have been paired by reflection.

\begin{cor}\label{band}
For each sign the lower limiting harmonic proportion conditional on
\(B(k)=1\) is at least \(11.756337\%\).
\end{cor}
\begin{proof}
Write \(B_0=B(k), B_3=B(k+1)\), \(d=\log(9/5)\), \(q=1-d\).
These are differences of two nested marks, with mean \(d\).
By \Lem{freeze} they can equally be tested at \(3k,3k+3\) in a
limiting law. The pair law and reflection give
\(\E B_0B_3=d^2\) and \(\E CB_0=\E CB_3=S\).
At weight \(z=1/2\),
\[
 \E[Cw_z(B_0)w_z(B_3)]
    =S+\tfrac14\E[C(1-B_0)(1-B_3)] .
\]
The two inner observables are now unweighted signs and the two outer
ones have second moment \(d+q/4\) on each component of \Prop{law}.
The homogeneous estimate \eqref{homogeneous} below gives
\[
 |S|\le 0.589286(d+q/4)+q^2/4<0.449582298.
\]
The smaller conditional proportion is \((d-|S|)/(2d)\), giving the claim.
\end{proof}

\subsection{Why triple frequencies do not determine the fourth}
One might try to bound the overlap \(g\) by modelling the smoothness
indicators at three sites. The following example illustrates the distinction
between these data and a four-site bound. It uses the affine processes of
\cite[Section 3.4]{sst}. Here \(O_n=1\) records a failed prime-factor
test in the model. Take independent uniform \(X,Y,Z\) on
\(\T=\R/\Z\), and put \(O_n=\ind_I(X+nY+n^2Z)\) for a set \(I\) of
length \(u=1-\log 2\). Substitution of \(b+sn\), \(s\ne0\) integral,
preserves the law by the triangular coefficient map with diagonal
\(1,s,s^2\). Any three distinct evaluations are independent by the
nonzero Vandermonde determinant. Thus \(Q=3u\).

The fourth evaluation is determined by the previous three. For
\(f=\ind_I\) and \(\widehat f(n)=\int_\T f(t)\ee^{-2\pi int}\,dt\),
the probability of four consecutive failures is
\begin{equation}\label{model}
 u^4+2\sum_{n\ge1}|\widehat f(n)|^2|\widehat f(3n)|^2 .
\end{equation}
Indeed the frequency relation is generated by \((1,-3,3,-1)\).
One can first smooth by Fej\'er kernels and pass to the limit by
telescoping under the uniform marginals.
Take disjoint arcs centred at \(0,\pm1/3\), of respective lengths
\(5u/7,u/7,u/7\). The probability in \eqref{model} equals
\[
 -\frac8{729}+\frac{8u}{63}-\frac{730u^2}{1323}+\frac{3712u^3}{3087}
       =0.0107795407\ldots .
\]
For a direct computation, choose one arc at each site, with centres
\(c_i\) and lengths \(l_i\). Put \(d=(1,-3,3,-1)\),
\(C_*=\sum_i d_ic_i\), \(b_i=|d_i|l_i\), \(H=\tfrac12\sum_i b_i\).
The contribution of that choice is
\[
 \frac1{54}\sum_{n\in\Z}\ \sum_{S\subseteq\{0,1,2,3\}}(-1)^{|S|}
      \left(n-C_*+H-\sum_{i\in S} b_i\right)_+^3 ,
\]
where \(y_+=\max(y,0)\), and only \(|n-C_*|\le H\) is needed.
This follows by convolving four intervals, with the factor
\(1/(3!\prod_i |d_i|)\). The \(3^4\) choices are summed exactly
in \texttt{checks/rates.py}. In particular even independence on
all triples is consistent with four consecutive failures
of probability \(1.07795407\ldots\%\). The value of \(Q\) here belongs to the model. The construction
gives no estimate for the arithmetic frequencies.

The same distinction persists at \(Q=1.10\) itself. Take a second process
\(O_n=\ind_{[0,u]}(X+nY)\) with independent Haar \(X,Y\). Its pairs
have the same law. Three consecutive sites have mass \(u^2/2\), and
both the sites \(0,1,3\) and the four consecutive sites have mass \(u^2/3\).
Indeed the first two hits force a signed step of modulus \(v\le u\).
For a last site \(j=2,3\), the length of available starting points is
\((u-jv)_+\) in either direction, since \(3u<1\) excludes a return
around the circle. Integrating gives \(u^2/j\).
This process has \(Q=5/3\). Mix it with the quadratic process,
giving the linear process weight
\[
  \omega=\frac{1.10-3u}{5/3-3u}.
\]
The denominators in \eqref{Q} are common to both processes, so the
mixture has \(Q=1.10\).

Now replace only the quadratic process by independent Bernoulli
variables of mean \(u\). Every three distinct quadratic evaluations
already have product Haar law. Thus the two mixtures agree on
\emph{every} triple of sites, and in particular on \(Q\). If \(P_4\)
denotes the value in \eqref{model} for the three arcs, the probabilities
of four consecutive failures are
\[
 \begin{aligned}
 \omega u^2/3+(1-\omega)P_4 &= 1.57355160\ldots\%,\\
 \omega u^2/3+(1-\omega)u^4 &= 1.42820758\ldots\%.
 \end{aligned}
\]
The two values give different \(g\) at identical triple laws.
This is why \eqref{qsigned} uses only inequalities for \(g\) that
follow from set inclusion. Both examples concern model processes.

\section{From marked progressions to four real functions}\label{reduce}
To prove \Prop{weighted} we start from the nilsystem reduction
of \cite[Proposition 4.2 and Lemma 4.3]{quartic}. The component
means needed here come directly from \Prop{law}. For the transfer of
fibre estimates in the original arithmetic law see
\cite[Section 9]{quartic}. For a related
disintegration over the Kronecker factor see
\cite[Lemma 4.2 and Theorem 4.3]{profiles}.
The matrix in \Sect{projection} and the homogeneous coefficient
\(K=294643/500000\) come from \cite[Section 5 and Appendix B.1]{quartic}.

The improvement uses three bounds on \(\|M+\sigma\,\mathrm{Id}\|\)
with \(\sigma>0\). They retain the angle between the two norm vectors.
We then track the losses at successive projections in \Sect{energy},
keeping separate second moments for the outer and inner pairs and
the first absolute moments at both inner sites. These constraints
give the four coefficients in \Prop{weighted}.

Let \(F_i\) be four real observables of mean zero and modulus at most one
on a totally ergodic component, with
\(\int |F_i|^2\le d_i\), \(d_i>0\). Write
\[
 \Lambda=\int F_0\,\D(F_1,F_2,F_3),\qquad D=\prod_{i=0}^3\sqrt{d_i}.
\]
In \eqref{ineq} we take
\[
 F_0=X_0w_z(H_0),\quad F_1=X_1H_1,\quad F_2=X_2H_2,\quad
 F_3=X_3w_z(H_3).
\]
By \Prop{law} the means vanish on almost every component, and
\begin{equation}\label{budgets}
 (d_0,d_1,d_2,d_3)=(v,p,p,v),\qquad
 D=pv,\qquad \|F_1\|_1=\|F_2\|_1=p .
\end{equation}
The arithmetic expectation in \eqref{ineq} equals the integral of
\(\Lambda\) over components, since its value on each line is preserved
before decomposition.

\subsection{The cost of nonzero vertical frequencies}
Project to the characteristic factor of order two and then approximate
by conditional expectations on a common finite nilfactor as in
\Lem{dual}. This time keep measurable inputs, so all norm bounds are
preserved. The zeroth input may also be projected, since the triple limit
is measurable on the characteristic factor. Telescoping in the integrated
average bounds the approximation error by the sum of the \(L^1\) errors.

At a finite stage write \(Y=G/\Gamma\). Take
\(G=\langle G^\circ,a\rangle\) as in \eqref{ziegler}, intersecting the
lattice with this subgroup. Next quotient both \(G\) and \(\Gamma\)
by \(\Gamma\cap Z(G)\), which acts trivially. These operations preserve
the nilsystem. In this reduced presentation the vertical group
\(V=[G,G]\) is a compact torus by Host and Kra
\cite[Section 4.3, (ii)--(v)]{hknil}. Indeed the system is minimal
since it is an ergodic nilrotation. In step two the commutators of
\(G^\circ\) with itself and with \(a\) generate a connected subgroup.
In particular the dual of \(V\) is torsion-free. The horizontal
quotient \(K_0=G/(V\Gamma)\) is a connected compact abelian
rotation. Denote the vertical means of the four functions by \(f_i\).
They are real, centred and bounded by one, and obey
\(\|f_i\|_1\le\|F_i\|_1\) and \(b_i=\|f_i\|_2^2\le d_i\).

Integrating \eqref{ziegler} in the starting point gives a progression
measure invariant under the coordinatewise translations
\[
  (v_0,\ v_0v_1,\ v_0v_1^2v_2,\ v_0v_1^3v_2^3),\qquad v_j\in V .
\]
Indeed \(v_0\) translates the initial point and \(v_1,v_2\) act in
\(H/\Delta\), using centrality. On \(K_0\) the progression is
\((x,x+y,x+2y,x+3y)\) with independent Haar \(x,y\).
In particular any two distinct sites are independent, since multiplication
by a nonzero integer on \(K_0\) is onto.

The three invariances force the vertical Fourier modes to be
\((-\chi,3\chi,-3\chi,\chi)\). This follows by setting to zero the sums
of their characters with coefficients \(1,i,\binom i2\), respectively.
The zero tuple contributes
\begin{equation}\label{horizontal}
 \Lambda_0=\int_{K_0^2} f_0(2u-w)f_1(u)f_2(w)f_3(2w-u)\,du\,dw.
\end{equation}
For a real function on a fibre, modes \(\chi,-\chi\) have equal moduli.
Thus the sum of fourth powers of all nonzero coefficients is at most
one half the square of their total energy. At a fixed horizontal
progression, H\"older in \(\chi\) gives a bound of one half the product
of the four square roots of the residual fibre energies. Multiplication by
three is injective on the dual, and any phases from choosing fibre origins
have modulus one. Cauchy--Schwarz on the two pairs of independent
horizontal coordinates gives
\begin{equation}\label{vert}
 |\Lambda-\Lambda_0|\le \tfrac12\prod_i\sqrt{d_i-b_i}
     \le \frac D2(1-\sqrt{P_0/D})^2,\qquad P_0=\prod_i\sqrt{b_i},
\end{equation}
at this finite stage. The last inequality follows by applying H\"older
on two points to the four vectors
\(((b_i/d_i)^{1/4},(1-b_i/d_i)^{1/4})\).
The Fourier calculation is justified first after smoothing in \(V\)
by positive real trigonometric approximate identities. Each coordinate
has Haar marginal, so \(L^1\) convergence removes the smoothing.

\subsection{Reduction to the circle with first absolute moments}
Convolve on \(K_0\) with positive trigonometric approximate identities.
The resulting real polynomials factor through a common torus since
their finitely many characters generate a torsion-free finitely generated
group. On that torus choose an integer vector \(v'\) and restrict each
polynomial to \(t\mapsto v't\) on the circle. Avoiding finitely many proper
hyperplanes preserves the means, squared norms and \eqref{horizontal}
exactly. For the last integral, avoid killing any nonzero frequency
pair in its expansion in the two variables. Approximate the absolute
values uniformly by trigonometric polynomials and include their
frequencies in the same choice. This preserves first absolute moments
to arbitrarily small error. If needed, multiply each inner profile by
\(p/(p+\epsilon)\) to restore \(\|f_i\|_1\le p\). This factor tends to
one. All the upper bounds to be proved are continuous in the relevant
norms, so passage to the limit is valid. In particular it suffices to
bound the sum of the horizontal modulus and the last expression of
\eqref{vert} on the circle.

\section{Alternating projections on the circle}\label{projection}
We recall the Fourier calculation behind
\cite[Section 5 and Appendix B.1]{quartic}, including the real-valued
estimate that constrains two of the frequency classes.
Write the current integral as
\[
 \Lambda_j=\int_{\T^2} A(u)B(w)E(2u-w)O(2w-u)\,du\,dw ,
\]
where the active pair is initially \(A=f_1,B=f_2\).
Use \(E,O\) here for the two passive functions. Set
\[
 T_3 f(y)=\tfrac13\sum_{b=0}^2 f(y+b/3),\qquad
 q_f=\frac{\|T_3f\|_2^2}{\|f\|_2^2}.
\]
Let \(P_j\) be the product of the four current \(L^2\) norms. For
\(a=q_A,b=q_B\) define
\begin{equation}\label{tx}
 t_j=\sqrt{ab},\qquad x_j=\sqrt{(1-a)(1-b)},\qquad e_j=1-t_j-x_j\ge0 .
\end{equation}
These are norm ratios at a projection step. In this part \(t_j\) is
unrelated to the selection probability.

Replace both active functions by their projections. Each projected
function is of the form \(f'(3y)\). With \(e=2u-w,\ o=2w-u\)
we have \(3u=2e+o,\ 3w=e+2o\). The pair \(e,o\) is Haar on
\(\T^2\). Reflecting \(o\) and the corresponding profile rewrites
the result in the same form with active and passive pairs exchanged.
This defines \(\Lambda_{j+1}\) and \(P_{j+1}=t_jP_j\).
After every two steps the Fourier indices of each original profile have
been restricted to multiples of three and divided by three, up to a sign.
Hence \(P_j\to0\) by Parseval and centring. Norms zero terminate the
descent. Ratios for a zero function can be assigned arbitrarily in
\([0,1]\) when multiplied by a zero norm.

\subsection{A real factor in a nonzero frequency class}
We shall use the following special case of \cite[(B.1)]{quartic}.
If \(O\) is real and centred, with the other three functions possibly
complex, then
\begin{equation}\label{real}
 |\Lambda_j|\le 2^{-1/2}P_j .
\end{equation}
By symmetry the same holds with \(E\) real and centred.
Here is the calculation with integral frequency variables.
For passive frequencies \(k,l\) the active frequencies are
\(l-2k,k-2l\). Put \(L=2l\) and double the first active frequency.
The resonances for these rescaled sequences are
\[
 i=L-4k,\qquad j'=k-L.
\]
Use zero extension on odd indices of the two rescaled sequences.
Denote the coefficient moduli by \(a_i,b_{j'},c_k,h_L\), respectively.
Their \(\ell^2\) norms are unchanged and \(h_L=h_{-L}\), \(h_0=0\).

Group nonzero \(L\) by their exponent of two.
Fix a layer \(\nu_2(L)=s\), put \(m=2^{s+1}\), and fix \(k\equiv r\bmod m\).
Cauchy--Schwarz groups \(h_L a_i\) against \(c_k b_{j'}\).
The map to \((k,j')\) is injective, with \(j'\equiv r-2^s\bmod m\).
The map to \((L,i)\) is also injective. The two classes
\(L\equiv\pm2^s\bmod 2m\) have equal \(h\)-energy and force
different classes of \(i\) modulo \(2m\), partitioning the class
\(2^s-4r\bmod m\). The sum on this layer and residue is therefore at most
\[
 2^{-1/2}\|h\|_{\nu_2=s}\|a\|_{2^s-4r,m}
       \|c\|_{r,m}\|b\|_{r-2^s,m},
\]
where subscripts denote restricted \(\ell^2\) norms.
Apply Cauchy--Schwarz in \(r\) to \(a,c\) together against \(b\),
then in \(s\) against \(h\). The pairs \((i,k)\) in the squared
\(a,c\) sum are disjoint across layers since \(\nu_2(i+4k)=s\).
This proves \eqref{real} first for polynomials. Pairwise independence
and Cauchy--Schwarz extend the integral continuously to four \(L^2\) inputs.

\subsection{The matrix seen by the next pair}
We recall the matrix of \cite[Appendix B.1]{quartic} to specify the
family to which the shifts will be applied.
Let \(a',b'\) be the projected energy fractions of \(E,O\), the next
active pair. For probability vectors \(p_i,r_i\), \(i\in\Z/3\Z\),
write \(h_i=p_i r_{i+d}\), \(w=\sum h_i\), \(m=\max h_i\), separately
for \(d=0,1,-1\). Define
\begin{equation}\label{channels}
 C_0=\sqrt w\quad(d=0),\qquad
 C_d=\begin{cases}\sqrt w,&2m\le w,\\
 (\sqrt m+\sqrt{w-m})/\sqrt2,&2m>w
 \end{cases}\quad(d=\pm1).
\end{equation}
Put
\[
 M=\begin{pmatrix} C_0/2&C_1/\sqrt2\\ C_{-1}/\sqrt2&0\end{pmatrix},
 \qquad u_a=(\sqrt{1-a},\sqrt a)^{\mathsf T},\qquad
 k(a,b)=\sup_{p,r} u_a^{\mathsf T} M u_b .
\]
We have
\begin{equation}\label{stepineq}
 |\Lambda_j-\Lambda_{j+1}|\le P_j x_j k(a',b').
\end{equation}

To see this, the active frequencies are equal modulo \(3\).
Discarding the projected term leaves residues \(1,1\) and their
conjugates. For \(1,1\) the possible passive residues \((k,l)\)
are \((-1,-1),(1,0),(0,1)\). Split each active residue further into
\(1+3i\bmod 9\), and let \(p_i,r_i\) be the relative energies of these
three parts. The difference of the two active frequencies is \(3(k-l)\)
when taken second minus first. Thus each passive residue pair fixes
\(d=k-l\bmod 3\), and the corresponding three active products use
subclasses \(i,i+d\). They are orthogonal in \(L^2(\T^2)\).
After normalisation their absolute inner products with the normalised
conjugate passive product form a vector of norm at most one by Bessel.
For \(d\ne0\) one passive factor is its residue-zero projection, hence
real and centred, and \eqref{real} bounds each entry by \(1/\sqrt2\).
Maximising the scalar product with \((\sqrt{h_i})_i\) gives
\eqref{channels}. If the unconstrained maximiser violates the cap, only
its largest coordinate needs to be capped, and the remaining squared
norm is \(1/2\). The conjugate active residues double the bound.
Since each real profile has equal energy on residues \(1,-1\),
the resulting three weights are precisely the entries in
\(u_{a'}^{\mathsf T}M u_{b'}\), times \(P_jx_j\).
This proves \eqref{stepineq}.

\subsection{Keeping the angle between the two norm vectors}
For \(t=\sqrt{ab},x=\sqrt{(1-a)(1-b)},e=1-t-x\), the inequality
\(\sum_d C_d^2\le1\) gives
\begin{equation}\label{geom}
 k(a,b)\le\tfrac12\sqrt{2-2t^2-x^2}
       \le (1+e/2)/\sqrt3 .
\end{equation}
The first bound is Cauchy--Schwarz on the three entries.
For the second use \(2t^2+x^2\ge 2(t+x)^2/3\) and the tangent at
\(e=0\). The homogeneous matrix estimate in \cite[Appendix B.1]{quartic}
and its three shifted versions, verified in \App{cert}, give
\[
 \|M\|_{2\to2}\le K=0.589286,\qquad
 \begin{array}{c|ccc}
 \sigma&0.0075&0.027&0.04\\ \hline
 \|M+\sigma\,\mathrm{Id}\|_{2\to2}\ \text{at most}
     &0.59545&0.61215&0.62400
 \end{array}
\]
Since \(u_a^{\mathsf T}u_b=1-e\), each shifted norm bound \(H\)
gives \(k\le H-\sigma+\sigma e\). Define \(\bar k(a,b)\) as the
minimum of \(K\), the first bound of \eqref{geom}, and the four
expressions \(c+he\) with
\begin{equation}\label{affine}
 (c,h)\in\{(0.577351,0.289),(0.58795,0.0075),
        (0.58515,0.027),(0.584,0.04)\}.
\end{equation}
These bounds are all valid simultaneously.

As \(x_j\le1-t_j\), summing \eqref{stepineq} first gives
\(|\Lambda_j|\le KP_j\). With \eqref{vert}, or H\"older on two points,
this proves the estimate used in \Sect{gridcross} and for the single band,
\begin{equation}\label{homogeneous}
 |\Lambda|\le K D .
\end{equation}
Indeed, for \(r_0=P_0/D\), one has
\(K r_0+\tfrac12(1-\sqrt{r_0})^2\le K\).
The rest of the proof uses the additional information in \eqref{budgets}.

\section{The first large loss of norm}\label{energy}
An estimate at one projection can be nearly sharp only if the next
pair has suitable norm fractions. We first keep track of this constraint
for two successive stages. Then we impose the different size restrictions
on the two pairs.

\subsection{Two successive deficits}
For \(P_j>0\) define \(\delta_j=K-|\Lambda_j|/P_j\).
If \(P_{j+1}=0\) the term \(t_j\delta_{j+1}\) below is zero.
By \eqref{stepineq},
\begin{equation}\label{delta}
 \delta_j\ge K e_j+x_j(K-k(a',b'))+t_j\delta_{j+1}\ge K e_j.
\end{equation}
Let \(t,x,e\) denote the current ratios and put
\[
 L(y)=\max\big(0,\max_{(c,h)\ {\rm in}\ \eqref{affine}}(K-c-hy)\big),\qquad
 \beta_0(a,b)=K e+\min_{0\le y\le1}\{xL(y)+Kt y\}.
\]
Taking \(y=e_{j+1}\) in \eqref{delta} gives
\(\delta_j\ge\beta_0(a,b)\). The following inequalities on the entire
unit square are verified by the two-variable subdivision in \App{cert}.
\begin{equation}\label{rows}
 K-\bar k(a,b)+g\beta_0(a,b)\ge b_g,\quad
 \begin{array}{c|rrr}
 g&0.047&0.070&2\\ \hline
 b_g&0.004410&0.005740&0.027550
 \end{array}
\end{equation}
The point is that the two nonnegative numbers
\(d_0'=K-k(a',b')\) and \(d_1'=\delta_{j+1}\) satisfy
\[
 d_0'+g d_1'\ge b_g,\qquad
 d_0'+(h/K)d_1'\ge K-c
\]
for the rows of \eqref{rows} and \eqref{affine}, respectively.
The second inequality uses \(\delta_{j+1}\ge K e_{j+1}\).
Let \(\mathcal P\) be this intersection of half-planes in the
nonnegative quadrant. We may therefore take
\begin{equation}\label{beta}
 \beta(a,b)=\max\big\{\beta_0(a,b),\
       K e+\min_{(d_0',d_1')\in\mathcal P}(xd_0'+td_1')\big\}
       \ \le\ \delta_j .
\end{equation}
If \(t=0\), the minimum after \(K e\) is zero, so the convention at
a terminating stage is harmless.

\subsection{Where to charge the earlier losses}
Set \(\tau=0.63\) and take the first stage \(j\) with \(t_j\le\tau\).
If none exists, \eqref{geom} gives
\(k(a_{i+1},b_{i+1})\le\sqrt{(1-\tau^2)/2}<0.55\) at every stage.
Telescoping, including \eqref{vert}, then gives \(0.55D\) as an upper
bound. A zero initial norm is also covered by \eqref{vert}.

At the chosen stage divide the product of the active norms by their
common squared norm bound \(d\), and call the result \(A\). Call the
analogous ratio for the passive norms \(B\). Both lie in \([0,1]\).
The letters \(A,B\) now denote numbers. Put
\[
 R=AB=P_j/D,\qquad S=P_{j-1}/D\ (j\ge1),\qquad S=R\ (j=0).
\]
The active pair at \(j\) had the same norms as the passive pair at
\(j-1\). This gives the first of the two upper bounds in
\begin{equation}\label{Srange}
 R\le S\le\min(A,R/\tau).
\end{equation}
For \(i\le j-2\), \(t_{i+1}\ge\max(\tau,R)\) since \(R\) is the
product of \(r_0\le1\) and all preceding fractions \(t_i\).
By \eqref{geom} the early losses and the vertical term can share
the coefficient
\[
 C_R=\max\left(\sqrt{\frac{1-\max(\tau,R)^2}{2}},
            \frac{1-\sqrt R}{2(1+\sqrt R)}\right).
\]
Indeed \(\tfrac12(1-\sqrt{r_0})^2\le C_R(1-r_0)\), and the early
horizontal losses are at most \(C_R(r_0-S)\) in units of \(D\).
The step immediately preceding \(j\) costs at most
\(\bar k(a,b)(S-R)\). Subtracting these bounds and \(R(K-\beta)\)
from \(K\) yields the guaranteed deficit
\begin{equation}\label{prefix}
 K-|\Lambda|/D\ \ge\
 (K-C_R)(1-S)+(K-\bar k)(S-R)+R\beta .
\end{equation}

\subsection{What can remain on a three-point fibre}
For a current active function \(f\), put \(v_f=\|f\|_2^2\) and
\(a=q_f\). The sum of the three pairwise products of three numbers
in \([-1,1]\) is at least \(-1\), by checking the vertices.
Expanding the square of their average and integrating gives
\(v_f(1-3a)\le2/3\). If the common bound \(d\) of this pair satisfies
\(d\ge d_*\), put
\[
 M_*(a)=
 \begin{cases}
 \min(1,2/[3d_*(1-3a)]),&a<1/3,\\
 1,&a\ge1/3.
 \end{cases}
\]
Then \(v_f/d\le M_*(a)\) and \(A^2\le M_*(a)M_*(b)\).

On an inner step \(d=p\) there is one more restriction. The first
absolute moment remains at most \(p\) through all preceding projections
and changes of variables. Use the three-valued rounding from
\cite[Appendix B.5]{quartic}. Given the values \(y_1,y_2,y_3\) on a
fibre, independently replace \(y_i\) by \(\operatorname{sgn}(y_i)\)
with probability \(|y_i|\) and by zero otherwise. Let \(L\) be the
average of the three draws. Its conditional mean is the fibre average
\(T_3f\) and its conditional variance is \(\sum_i(|y_i|-y_i^2)/9\).
Since \(L\in\frac13\Z\), we have
\(\lvert\E L\rvert\le\E|L|\le3\E L^2\) conditionally. Integrating gives
\begin{equation}\label{trit}
 \|T_3 f\|_1\le3\|T_3 f\|_2^2+\|f\|_1-\|f\|_2^2 .
\end{equation}
For \(U_a=\|T_3 f\|_1/p\), and likewise \(U_b\), this implies
\begin{align}
 U_a &\le \min\left(1,\sqrt{a/d_*},\
             1-(1-3a)_+ A^2/M_*(b)\right), \label{uone}\\
 U_aU_b&\le\left(1-A\sqrt{(1-3a)_+(1-3b)_+}\right)^2 .\label{utwo}
\end{align}
For \eqref{uone} use \(v_f/p\ge A^2/M_*(b)\), contraction and
Cauchy--Schwarz. For \eqref{utwo} multiply the two bounds
\(1-(1-3a)_+v_f/p\) and its partner before replacing either energy.
The product of the two relative energies is exactly \(A^2\), so the
arithmetic--geometric mean inequality gives the displayed square.

The two projected active coordinates are independent and the passive
functions have modulus at most one. Hence
\(|\Lambda_{j+1}|\le p^2 U_aU_b\). Since \(p\le v\),
\eqref{stepineq} allows the term \(R\beta\) in \eqref{prefix} to be
replaced at an inner step by
\begin{equation}\label{tail}
 \max\{R\beta,\ RK(1-x)-U_aU_b\}.
\end{equation}
This is where retaining two separate pairs matters. The factor \(A\)
in \eqref{utwo} and the constraint \(S\le A\) in \eqref{Srange}
would both be weakened by keeping only \(R\).

\begin{proof}[Conclusion of the proof of \Prop{weighted}]
For an inner step take \(d_*=0.6931\), and for an outer step use the
corresponding \(v_*\) of \Prop{weighted}. The covering verification in
\App{cert} gives a lower bound \(K-\kappa\) for the right side of
\eqref{prefix}, using \eqref{tail} on inner steps, throughout
\[
 0\le a\le b\le1,\quad \sqrt{ab}\le\tau,\quad
 0\le A,B\le1,\quad A^2\le M_*(a)M_*(b),
\]
with \(S\) in the range \eqref{Srange}.
The order of \(a,b\) is immaterial by transposition of the matrix
and symmetry of the bounds. Thus \(|\Lambda|\le\kappa D\) on every
finite factor considered. Passing to the inverse limit and integrating
over components gives \eqref{ineq}.
\end{proof}

\appendix

\section{Verifying the numerical inequalities}\label{cert}
The numerical part consists of bounds on two compact domains, followed
by scalar substitutions. We give the predicates and the subdivision rule
so each check can be implemented independently. The four Python files
in \texttt{checks/} use integer or rational arithmetic. These files and the
launcher \texttt{verify.py} are in the source archive on \href{https://doi.org/10.5281/zenodo.25165463}{Zenodo}. The qualitative proof in \Sect{connected} uses
none of these checks.

\subsection{The four matrix norms}
Put \(W_d=C_d^2\), \(M=\left(\begin{smallmatrix}A&B\\C&0\end{smallmatrix}\right)\),
\(G=H^2\), \(L=\sigma(\sigma+A)\). As \(\sum W_d\le1\),
the sum of the squared singular values of \(M+\sigma\,\mathrm{Id}\)
is at most \(1/2+\sigma+2\sigma^2<2G\) for the four rows below.
The determinant test for the larger squared singular value to be at most
\(G\) is therefore
\begin{equation}\label{det}
 G W_0+2G(W_1+W_{-1})-W_1W_{-1}
       +8(G+BC)L-4L^2\le4G^2 .
\end{equation}
This follows by expanding the characteristic polynomial at \(G\),
using \(\det(M+\sigma\,\mathrm{Id})=L-BC\).

Represent each probability vector by \((s,(1-s)t,(1-s)(1-t))\).
A simultaneous permutation of the three coordinates either preserves
or exchanges the two nonzero channels, and transposition preserves the
norm. We need only the part where the first vector is nonincreasing.
On a box, enclose each \(h_i\) by multiplying its coordinate bounds.
The support-function description in \eqref{channels} shows that \(W_d\)
increases in each \(h_i\). Also \(W_{\pm1}\le1/2\), since the individual
cap and \(\sum_i\sqrt{h_i}\le1\) give \(C_{\pm1}\le1/\sqrt2\).
Use the resulting intervals for \(A,BC,L\), taking the lower bound for
\(L^2\) in the negative term. For lower bounds \(j\le W_1,\ k\le W_{-1}\),
use \(W_1W_{-1}\ge jW_{-1}+kW_1-jk\).
The remaining coefficients \(G,2G-k,2G-j\) are nonnegative.

For \(d=\pm1\), every \(i\) and \(0<y\le1\), one has
\begin{equation}\label{tangent}
 W_d\le\frac{1+y}{2}h_i+
       \frac{1+1/y}{2}\sum_{l\ne i}h_l .
\end{equation}
Indeed, for a unit vector \(z\) with \(z_i^2\le1/2\), the second factor
of weighted Cauchy--Schwarz is
\(2[z_i^2+y(1-z_i^2)]/(1+y)\le1\). This proves the bound globally.
At the box centre use \(\sum h_i\) if the largest entry \(m\) does not
exceed the rest \(b\). Otherwise use its index in \eqref{tangent} with
\(y=2^{-15}\max(1,\lfloor 2^{15}\sqrt{b/m}\rfloor)\).
After this substitution the expression is separately affine in the four
parameters. Check it at all sixteen corners, using \(W_0=\sum_i p_i r_i\)
there. \texttt{matrices.py} uses units of \(2^{-26}\) for the enclosing
bounds, evaluating the affine part at the corners with exact integers.

\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
\(\sigma\)& \(H\)& Terminal boxes & Maximum depth\\
\midrule
0&0.589286&50\,288&52\\
0.0075&0.59545&54\,613&36\\
0.027&0.61215&207\,318&36\\
0.04&0.62400&106\,641&31\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Projection fractions and norm products}
In \texttt{pairs.py} the variables \(y,z\in[0,1]\) parametrise
\(\sqrt a=2y/(1+y^2)\), \(\sqrt{1-a}=(1-y^2)/(1+y^2)\), and
likewise for \(b,z\). In particular
\[
 e=\frac{2(y-z)^2}{(1+y^2)(1+z^2)}.
\]
Use monotonicity for each sine and cosine coordinate, and the distance
between intervals for the lower bound on \(|y-z|\). Thus lower bounds
for \(t,x,e\), an upper bound for \(x\), and \(\bar k\) from above
are available. To lower bound \(\beta_0\), test the endpoints and all
intersections in \([0,1]\) of the affine functions in \(L(y)\),
including zero. Their coefficients in the objective are nonnegative.
Testing \eqref{rows} on the ordered square takes \(11\,852,\ 8\,773,\ 4\,936\)
terminal boxes, respectively. For \eqref{beta} use the vertices of the
lower boundary of \(\mathcal P\), obtained by intersecting the lines
and the axes. All intersections are computed as rationals before rounding
the two nonnegative coordinates down.

For the four-variable calculation take a box in \(y,z,A,B\).
Discard it if it cannot meet \(y\le z\), \(t\le\tau\), or the upper
bound on \(A^2\) from \Sect{energy}. Otherwise truncate the upper endpoint
\(A_+\) by this bound, and write \(R_-,R_+\) for product bounds.
Let \(C_+=C_{R_-}\) rounded up and \(k_+\) bound \(\bar k\) from above.
The first two terms of \eqref{prefix} have lower bound
\[
 (K-C_+)(1-S_*)+(K-k_+)(S_*-R_+),\quad
 S_*=\begin{cases}
  \min(A_+,R_+/\tau),& k_+\ge C_+,\\
  R_+,&k_+< C_+ .
 \end{cases}
\]
Indeed, minimise the affine expression in \(S\) using \eqref{Srange},
then use monotonicity in \(R\) with \(C_+,k_+\) fixed.
Use \(R_-\) for \(R\beta\) and for the positive product in
\eqref{tail}. For the latter bound \(U_a U_b\) from above by the
smaller of \eqref{utwo} and the product from \eqref{uone}, using lower
\(A\) and upper \(a,b\). A box closes if the resulting sum is at least
\(K-\kappa\).
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(v_*\)& \(\kappa\)& Inner boxes & Outer boxes & Maximum depths (inner, outer)\\
\midrule
0.7580&0.58550&465&311&31,\ 54\\
0.7698&0.58510&622&338&32,\ 52\\
0.7898&0.58468&996&351&39,\ 49\\
0.8000&0.58448&2\,063&379&52,\ 52\\
\bottomrule
\end{tabular}
\end{center}
In these calculations the subdivision grid is \(2^{-22}\), and
interval tests use units of \(10^{-10}\). Both covering programs start
with the closed unit cube, accept a box only by a sufficient test, and
otherwise bisect a longest edge, breaking ties in favour of the last
coordinate. They halt with an error if no bisection is possible.
Integer division and integer square roots are rounded outwards.
The counters include boxes excluded by symmetry or feasibility.

\subsection{Percentages and strict signs}
For \(1\le y\le3\), \texttt{rates.py} encloses \(\log y\) using the
first 56 terms of \(2\sum_{j\ge0}v^{2j+1}/(2j+1)\),
\(v=(y-1)/(y+1)\), and the bound \(2v^{113}/(113(1-v^2))\)
for the tail. For \(h=1/\beta-2\in[0,1/4]\), integrate
\[
 \frac{\log(1+h)}{2+h}=\sum_{n\ge1}(-1)^{n+1}c_nh^n,\qquad
 c_0=0,\quad c_n=(c_{n-1}+1/n)/2 .
\]
Since \(0\le c_n\le1\), the integral remainder after 32 terms is at most
\(h^{34}/(34(1-h))\) in modulus. The enclosure of \(\sqrt{17}\) uses
adjacent multiples of \(10^{-40}\). For the six substitutions in
\Sect{count}.3 the code tests the exponents against \(1/2\) as exact
fractions. The lower bound \(\log 2\) on the densities then follows
by monotonicity. Interval arithmetic checks the other parameter
restrictions, the eighteen lower bounds on \(z,v,\Phi\), both terms
of \eqref{uncond} and the six maxima for \(K\).
It also checks the strict signs and margins in \eqref{qsigned},
\eqref{qeasy} at \(1.05\), the two values of \(q_c\), the crossing
with \(0.0000628\), and the band calculation. The same enclosures check the
unequal-exponent example, the four-site law in \Sect{intro} and the
word bound in \Sect{words}. For the arcs in \Sect{examples},
the program checks the sign of each affine argument of the positive
part throughout \(0.3068\le u\le0.3069\), before expanding the cubes. It then
encloses both fourfold probabilities at \(Q=1.10\).

To reproduce the checks, run \texttt{python3 verify.py} in the source
directory with Python 3.9 or later. No third-party modules or stored
search results are needed.

\section{Eight finite grids of progression steps}\label{grids}
This appendix completes the square-root assertion of \Thm{main}
and supplies the comparison column of Table~\ref{tab:shares}.
We use only the two comparisons of \Sect{connected} and the one-site
and two-site laws. The Fourier improvement is made in \Sect{gridcross}
after integration over the components.

\begin{prop}[Joint masses from a finite grid]\label{gridprop}
For each row of Table~\ref{tab:grids} with exponents
\((\alpha,\alpha,\theta)\), one has \(L_*\ge M/2\).
\end{prop}

\subsection{Two pairs of inequalities}
Work in the finite-dimensional model of \Sect{connected}. Write
\(u_1=u_2=u\), \(u_3=a\) and
\[
 d=1-2u-a,\qquad e=1-u-2a,\qquad g=1-3u .
\]
Choose \(S_t\) by \Lem{flow} for the \(\eta\) in the row.
Use \eqref{fixed} with displacements \((3s,2s,s,0)\) and
\((-s,0,s,2s)\). For either sign, suppressing the subscript on
\(m_\sigma\), this gives
\begin{align}
 2m&\ge f_1(2s)[d-f_0(3s)-f_2(s)],&
 2m&\ge f_2(s)[d-f_0(3s)-f_1(2s)],\label{ga}\\
 2m&\ge f_2(s)[e-f_0(s)-f_3(2s)],&
 2m&\ge f_3(2s)[g-f_0(s)-f_2(s)].\label{gb}
\end{align}
In particular the two coefficients in \eqref{gb} can differ.

Assume \(2m<M\). Suppose on an interval \([0,s]\) two continuous
nonnegative functions \(F,G\) starting at zero satisfy
\(F(A-G)<M\), \(G(B-F)<M\), with \(A,B>0\), \(AB>4M\).
Then at time \(s\), coordinatewise,
\[
 (F,G)\ \le\ \mathcal B(A,B)
  :=\frac{2M}{1+\sqrt{1-4M/(AB)}}\,(1/A,1/B).
\]
Let \(w\) be the smaller root of \(ABw(1-w)=M\). At the first
contact with \(F=Bw\) or \(G=Aw\), the other coordinate is at most
its own threshold. Thus \(F(A-G)\) or \(G(B-F)\) is at least \(M\),
a contradiction. The order \(Bw,Aw\) matters in \eqref{gb}.

For \(s>0\), whenever both arguments are positive and their product
exceeds \(4M\), put
\begin{align*}
 (A_1(s),A_2(s))&=\mathcal B(d-\eta\lceil3s\rceil,d-\eta\lceil3s\rceil),\\
 (B_2(s),B_3(s))&=\mathcal B(e-\eta\lceil s\rceil,g-\eta\lceil s\rceil).
\end{align*}
Use zero at \(s=0\). By \Lem{flow} the same lower bounds for the
coefficients apply throughout \([0,s]\). Thus these pairs bound
\((f_1(2s),f_2(s))\) and \((f_2(s),f_3(2s))\), respectively.

\subsection{The time lists and the certificate}
Take \(\beta=1/2\) in \Lem{families}, and draw both steps independently
and uniformly from \(\{0,1/6,\ldots,(N-1)/6\}\).
At sites \(1,2,3\) the lists are shifted by \(3,0,-1\) places.
Since \(N\ge3\), the three distances are \(3/N,0,1/N\), so
\(D=d-(3u+a)/N\). Write \(h'-h=l/6=w\) and set
\[
  s_1=|w+1/2|/2,\qquad s_2=|2w|,\qquad s_3=|3w-1/2|/2 .
\]
We need upper bounds \(U_1,U_2,U_3\) for the three quantities
\(f_1(2s_1),f_2(s_2),f_3(2s_3)\). Use the indicated row of
\[
\begin{array}{c|ccc}
 &U_1&U_2&U_3\\ \hline
 \mathrm A
 &A_1(s_1)&A_2(s_2)&
 \displaystyle\frac{M}{g-\eta\lceil s_3\rceil-A_2(s_3)}
 \\[8pt]
 \mathrm B
 &\displaystyle\frac{M}{d-\eta\lceil3s_1\rceil-B_2(s_1)}
 &\min\{B_2(s_2),A_2(s_2)\}& B_3(s_3).
\end{array}
\]
For \(s_i=0\) use \(U_i=0\). Only in the minimum may the term
\(A_2(s_2)\) be omitted if unavailable. The two quotients follow
from the second inequality of \eqref{gb} and the first of \eqref{ga},
respectively. All required denominators are checked positive.

\begin{proof}[Proof of \Prop{gridprop}]
Each difference \(l\) occurs with multiplicity \(N-|l|\). It suffices
to check
\begin{equation}\label{testgrid}
  D>M/\eta,\qquad
  (D-M/\eta)^2-V_*>0,\qquad
  V_*=\sum_{|l|<N}\frac{N-|l|}{N^2}(U_1+U_2+U_3).
\end{equation}
Indeed \(V\le V_*\) in \eqref{twolists} would force \(2m>M\).
Both strict tests hold in Table~\ref{tab:grids}. Thus \(2m\ge M\)
for either sign in every model. The same approximation, integration
and extraction as in \Sect{cubic} prove the result.
\end{proof}

\begin{table}[!ht]
\centering\small
\caption{Inputs to \eqref{testgrid}. The last column is a strict lower
bound for \((D-M/\eta)^2-V_*\).}\label{tab:grids}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}ccccrrr@{}}
\toprule
\(\alpha\)&\(\theta\)&Rule&\(N\)&\(\eta\)&\(M\)&Margin\\
\midrule
0.450&0.600&A&45&0.001670&\(4.040\cdot10^{-5}\)&\(3.60\cdot10^{-6}\)\\
0.4802&1/2&B&34&0.00878&\(2.960\cdot10^{-4}\)&\(3.38\cdot10^{-5}\)\\
0.487&0.487&B&37&0.00986&\(3.200\cdot10^{-4}\)&\(3.46\cdot10^{-5}\)\\
0.490&0.490&B&43&0.00766&\(2.230\cdot10^{-4}\)&\(3.31\cdot10^{-5}\)\\
1/2&0.4535&B&31&0.00730&\(2.830\cdot10^{-4}\)&\(3.07\cdot10^{-5}\)\\
1/2&1/2&B&76&0.002605&\(4.150\cdot10^{-5}\)&\(1.13\cdot10^{-6}\)\\
0.510&0.510&B&323&0.0001635&\(6.590\cdot10^{-7}\)&\(2.67\cdot10^{-7}\)\\
0.513&0.513&B&2701&0.000002415&\(1.185\cdot10^{-9}\)&\(3.59\cdot10^{-9}\)\\
\bottomrule
\end{tabular}
\end{table}

\subhead{The square-root row}
Here \(u=a=1-\log 2\), \(D=1-3u-4u/76>0.06329\) and
\(V_*<0.002241882\). With \(M=0.00004150\) this gives the joint
mass \(M/2=0.00002075\) in \Thm{main}. Since \(t\le1-3u+3u^2\)
by \eqref{mass}, each sign accounts for at least \(0.00573\%\)
of the selection before using any Fourier estimate. With the weight in
\Sect{gridcross}, the result is at least \(0.00628\%\).

\subhead{Directed arithmetic}
The program \texttt{grids.py} checks the stated parameters directly.
For a rational exponent \(\alpha\) it bounds \(-\log\alpha\)
as in \App{cert} with 50 terms, using
\(v=(1-\alpha)/(1+\alpha)\) and tail at most
\(2v^{101}/(101(1-v^2))\). For \(h=(1/\alpha-2)_+\le3/10\)
it uses 40 terms of the integrated series with remainder at most
\(h^{42}/(42(1-h))\). It rounds the failure probabilities outwards
in units of \(10^{-22}\). Upper failure probabilities lower the
arguments of \(\mathcal B\) and the value of \(D\).
Rounding each square root down by integer square root and each
resulting bound up in the same units gives a rational upper bound
on the entire sum. The two inequalities in \eqref{testgrid} and
the last column of Table~\ref{tab:grids} are checked before rounding
the displayed results. For the share within the selection the script
uses upper endpoints for \(T\) and \(R_z\) in \Sect{gridcross} and
checks the two percentage columns separately. It also enumerates the \(7\,776\)
pointwise inequalities underlying \eqref{ga}--\eqref{gb}.

\section{How much of the three-prime coefficient cancels?}\label{divisors}
Return to the common threshold \(T=\sqrt{2Z+3}\) and write
\(E=E_{1/2}\) in this appendix. We explain why the full sign on \(E\)
appears when collecting divisors of the three neighbours. The distinction
between a selected part of a coefficient and the full coefficient matters
even in the example \(x=90\) from \Sect{intro}.

\subsection{Two allocations of the same divisor coefficients}
For an integer \(m\) let \(m_{\mathcal B}\) denote its part supported
on a set of primes \(\mathcal B\), including multiplicities. Put
\[
 N=(x+1)(x+2)(x+3),\quad z=Z^\ep,\quad
 L_z=\lambda(x)\lambda(N_{\le z}),\qquad h(b)=2^{\omega(b)}\lambda(b),
\]
where \(\omega\) counts distinct primes. For \(z<T\),
\[
 C(k)=L_z\sum_{b\mid N_{>z}}h(b).
\]
Indeed \(1+2\sum_{j=1}^a(-1)^j=(-1)^a\).
On \(E\), \(x+j=a_jq_j\) with three distinct primes \(q_j>T\)
of exponent one. Put \(D=q_1q_2q_3\). The single term at \(D\) is
\(-8L_z\). Let \(z<w\le T\) and \(M=N_{(z,w]}\). For each \(d\mid M\),
assign the fraction \(2^{-\omega(d)}\) of the coefficient at \(Dd\)
to the term at \(D\), including \(d=1\). There are \(8\cdot2^{\omega(d)}\)
unit copies of that coefficient, so this takes exactly eight with their
original sign. Since \((D,M)=1\), summing all these fractions gives
\[
 \sum_{d\mid M}2^{-\omega(d)}h(Dd)
     =-8\sum_{d\mid M}\lambda(d)=-8\ind_{\{M\ {\rm square}\}}.
\]
If we take only squarefree \(d\) instead, the last sum becomes
\(\sum_{d\mid M}\mu(d)=\ind_{\{M=1\}}\). Thus a prime occurring
twice in the band also gives cancellation in this second allocation.
With the original common factor and selection the second group is
\begin{equation}\label{group}
 G_w=-8L_z\ind_E\ind_{\{M=1\}},\qquad
 G_T=8C(k)\ind_E\ind_{\{\pv(a_1a_2a_3)\le z\}} .
\end{equation}
At \(w=T\) and \(M=1\), \(N_{>z}=D\), giving the second equality.
Among allocations that retain the term at \(D\) in full and only use
partners \(Dd\), \(1<d\mid M\), this achieves the smallest possible
absolute value pointwise. When \(M=1\) there is no partner.

Summing \emph{all} coefficients containing \(D\) gives
\begin{equation}\label{whole}
 L_z\ind_E\sum_{D\mid b\mid N_{>z}}h(b)
   =-8L_z\ind_E\lambda(N_{>z}/D)=8C(k)\ind_E .
\end{equation}
The equalities on \(E\) are extended by zero off \(E\).
After \eqref{group} the remainder of this family is exactly
\begin{equation}\label{remainder}
             8C(k)\ind_E-G_T .
\end{equation}
For \(Z=64,\ z=5,\ x=90\), the cofactor product is \(7\cdot4\cdot3\).
The isolated term is \(+8\). The coefficient at \(7D\) contributes
\(-16\), so half of it cancels the first term. Here \(G_T=0\) while
\eqref{remainder} equals \(-8\). At \(x=84\) the cofactors are \(5,2,3\),
and \(G_T=+8\) is the entire family. This expansion concerns the
Liouville divisor identity. Localised Vaughan remainders with prescribed
divisors, as in \cite{vaughan}, have different coefficients.

\subsection{The saved mass and the order of limits}
Let \(\mu_Z\) give the multiples of three in \([Z,2Z)\) weights proportional
to \(1/x\). For fixed \(\ep\) first let \(Z\to\infty\) through powers of
two. We claim that
\begin{equation}\label{cube}
 \limsup_{Z\to\infty}\E_{\mu_Z}|G_T|\ll\ep^3\qquad(\ep\downarrow0).
\end{equation}
For the shorter band \(w=Z^{\sqrt\ep}\), the upper and lower limits
of \(\E_{\mu_Z}|G_w|\) are both of order \(\ep^{3/2}\) as
\(\ep\downarrow0\). The latter order is optimal for the restricted
allocations just described.

Write \(H(w)=\{N_{(z,w]}=1\}\) and take \(w=Z^\eta\),
\(0<\ep<\eta\), with \(\eta\) sufficiently small.
For squarefree \(d\) supported on the band the Chinese remainder theorem
and partial summation give
\[
 \mu_Z(d\mid N)=\frac{3^{\omega(d)}}d+
                 O(3^{\omega(d)}/Z).
\]
There are three distinct roots at each prime and they are compatible with
the class \(0\bmod3\). Use the fundamental lemma of the sieve
\cite[Theorem 3.6]{ford} with level \(Z^{1/3}\).
The dimension bound follows from Mertens' theorem for \(3/q\), also
when primes outside the band are omitted. The sum of remainders is
\(O(Z^{-2/3}\log^2 Z)\), by \(3^{\omega(d)}\le\tau_3(d)\), where
\(\tau_3\) counts ordered factorisations into three factors. Thus
\begin{equation}\label{sieve}
 \mu_Z(H(w))=V_3\{1+O(e(1/(3\eta)))\}+o_{\ep,\eta}(1),
 \qquad V_3=\prod_{z<q\le w}(1-3/q)\sim(\ep/\eta)^3 ,
\end{equation}
with products over primes. Here \(e(s)\ll\exp(-c_0s\log s)\)
for sufficiently large \(s\) and some absolute \(c_0>0\). We use the
same notation for the bounded dimensions below. In all applications
the upper sieve prime is at most the square root of the level.
For one fixed small \(\eta\), \(H(T)\subset H(w)\), which proves
\eqref{cube}. The square condition in the first allocation on this
shorter fixed-\(\eta\) band differs from \(H(w)\) by a set of measure
\(O(\sum_{z<q\le w}(q^{-2}+Z^{-1}))\ll1/z+w/Z\).
For \(\eta=\sqrt\ep\), \eqref{sieve} gives mass
\((1+o(1))\ep^{3/2}\) in the successive limits.

\subsection{The three primes after excluding a short band}
For the lower bound we must retain actual large factors after the
exclusion. Put \(\eta=\sqrt\ep\), \(w=Z^\eta\), and \(E_j=\{\pv(x+j)>T\}\).
We prove
\begin{equation}\label{sievemarg}
 \lim_{\ep\downarrow0}\limsup_{Z\to\infty}
   |\mu_Z(E_j\mid H(w))-\log 2|=0\qquad(1\le j\le3).
\end{equation}
It then follows that the conditional probability of \(E\) is at least
\(3\log2-2-o(1)\). Together with \eqref{group} and \eqref{sieve},
this proves the claimed order for the shorter band.

Fix \(0<\xi<1/4\), then take \(\ep\) small enough that
\(\eta=\sqrt\ep<\xi/4\). In particular \(\eta<1/12\).
Throughout this argument first let \(Z\to\infty\), then
\(\ep\downarrow0\), and finally \(\xi\downarrow0\).
On \(E_j\) write \(x+j=bq\) with \(q>T\) prime, uniquely.
First take \(Z^\xi\le b\le\sqrt Z/2\). The inequality \(q>T\) is
then automatic on the dyadic interval for large \(Z\).
Replacing \(1/(bq-j)\) by \(1/(bq)\) incurs relative error \(O(1/Z)\).
The cofactor \(b\) must avoid the band. For each band prime \(r\),
the two remaining neighbours exclude two distinct invertible classes of
\(q\bmod r\). The class modulo three contributes the density
\[
 s_j(b)=
 \begin{cases}
  \tfrac12\ind_{3\nmid b},&j=1,2,\\
  \ind_{3\mid b},&j=3 .
 \end{cases}
\]
Its mean over \(b\bmod3\) is \(1/3\).
Put \(X=Z/b\) and \(V'_2=\prod_{z<r\le w}(1-2/(r-1))\).
For this \(b\), the sum of \(1/q\) over allowed primes in
\([(Z+j)/b,(2Z+j)/b)\) is
\begin{equation}\label{bv}
 \frac{\log2}{\log X}
 \left\{s_j(b)V'_2\big(1+O(e(c_1/\eta))\big)
           +O_A((\log Z)^{-A})+o(1)\right\}
\end{equation}
with \(c_1>0\) absolute and the \(o(1)\) uniform in \(b\)
at fixed exponents. The same formula holds for \(b<Z^\xi\) avoiding
the band.

Here are the error estimates in \eqref{bv}. Use the fundamental lemma
at level \(X^{1/3}\) on this prime interval with densities \(2/(r-1)\).
Here \(X\ge\sqrt Z\), so \(w=Z^\eta\le X^{1/6}\), as required by
\cite[Theorem 3.6]{ford}.
For \(d\le X^{1/3}\) the \(2^{\omega(d)}\) exclusions give at most
that many classes per allowed residue modulo three, with modulus \(3d\).
Let \(R_d\) be the largest error for a reduced class modulo \(3d\)
in the prime counting function up to any endpoint at most \(3X\),
relative to \(\operatorname{li}(y)/\ph(3d)\).
Use the maximal form of Bombieri--Vinogradov
\cite[Theorem 9.2.1, (9.27)]{cm}, also \cite[Theorem 3.4]{ford}.
For every fixed \(B>0\) we eventually have
\(3X^{1/3}\le(3X)^{1/2}/(\log(3X))^B\). Thus
\(\sum_{d\le X^{1/3}} R_d\ll_A X(\log X)^{-A}\) for every fixed \(A\).
Since \(R_d\ll X\log X/d\), Cauchy--Schwarz gives
\[
 \sum_{d\le X^{1/3}}2^{\omega(d)}R_d
 \le\left(\sum R_d\right)^{1/2}
     \left(\sum 4^{\omega(d)}R_d\right)^{1/2}
 \ll_A X(\log X)^{-A},
\]
using a larger exponent in the first sum and
\(\sum_{d\le X}4^{\omega(d)}/d\ll(\log X)^4\).
Partial summation contributes \(O(1/X)\) times this error.
The main prime integral is \((\log2+o(1))/\log X\), and
\(\log(X^{1/3})/\log w\ge 1/(6\eta)\) since \(X\ge\sqrt Z\).
This proves \eqref{bv}.

For \(V_1=\prod_{z<r\le w}(1-1/r)\), sieve the cofactors in prefixes
of length \(y\ge Z^\xi\), with weight \(s_j(b)\) and level \(Z^{\xi/2}\).
The divisibility counts are \(y/(3d)+O(1)\) by periodicity.
Their sifted density is \(V_1/3\) up to relative error
\(O(e(c_2\xi/\eta))\) and absolute \(o_{\ep,\xi}(1)\), uniformly
in these prefixes, once \(\eta<\xi/4\). Summing by parts with weight
\(1/(b\log(Z/b))\) yields the integral
\[
 \int_\xi^{1/2}\frac{dt}{1-t}=\log(2(1-\xi)).
\]
The normalising sum on the multiples of three is
\((\log2)/3+O(1/Z)\). At each band prime the two sieve factors multiply
to \(1-3/r\), so \(V_1V'_2=V_3\) exactly. After division by
\eqref{sieve}, the contribution of the middle range therefore tends
to \(\log(2(1-\xi))\) in the successive limits, with \(\xi\) fixed.

For \(b<Z^\xi\) and \(\eta<\xi\), the sum of \(1/b\) over admissible
cofactors is at most
\(V_1\prod_{r\le Z^\xi}(1-1/r)^{-1}\ll V_1\xi\log Z\).
Together with \eqref{bv} this contributes \(O(\xi)\) after normalisation.
For \(\sqrt Z/2<b\le T\) the unrestricted mass is \(O(1/\log Z)\)
by counting primes with \(q\asymp\sqrt Z\). Larger \(b\) are impossible.
Letting \(\xi\downarrow0\) proves \eqref{sievemarg}.

\subhead{Returning to the complete family}
The estimate \(O(\ep^3)\) in \eqref{cube} applies only to \(G_T\).
The full family \eqref{whole} has absolute value \(8\ind_E\).
For its signed mean \Thm{rates} and \Lem{freeze} give
\[
 |\E_I[8C\ind_{E_{1/2}}]|
   \le 8(1-0.0001256)\Prob_I(E_{1/2})+o(1)
      \qquad(H_I\to\infty).
\]
This is a saving in a signed mean over long harmonic windows.
It neither evaluates the signed mean of \eqref{remainder} on a single
dyadic interval nor controls the complement of the selection. In
particular, the two-sign result does not imply cancellation of the
unrestricted quartic correlation.

\Needspace{10\baselineskip}
\pdfbookmark[1]{Computations and AI assistance}{computations}
\section*{Computations and AI assistance}
The five programs in the Zenodo archive check the finite
inequalities in Appendices~\ref{cert} and~\ref{grids}, the
proportions in \Sect{count}, the two mixtures in \Sect{examples}
and the examples in \App{divisors}.
The finite bounds use integer or rational arithmetic.
The computations do not check the limiting arguments.

OpenAI language models assisted substantially with the development of
this work. The earlier analysis in \cite{quartic} records assistance
from GPT-5.6 Sol, GPT-6 Astra Pro and Codex. For the present paper,
OpenAI Codex (GPT-6) assisted with the mathematical arguments, the
literature review, the English text, the verification programs and
the preparation of the files. No formal verification or independent
human review is claimed.

\begingroup
\small\raggedright
\Needspace{8\baselineskip}
\pdfbookmark[1]{References}{refs}

\endgroup

\end{document}